\documentclass[11pt]{amsart}

\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[hidelinks,pdfauthor={},pdfcreator={},pdfproducer={},
  pdftitle={Generic Morse property of Bloch bands and nondegenerate spectral gap edges for periodic divergence-form operators},
  pdfsubject={},pdfkeywords={}]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{maintheorem}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\crefname{maintheorem}{Theorem A}{Theorem A}
\crefname{theoremB}{Theorem B}{Theorem B}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Tstar}{\mathbb{T}^{*}}
\newcommand{\TTR}{\mathcal{T}_{\mathrm{TR}}}
\newcommand{\Sym}{\mathrm{Sym}_d}
\newcommand{\X}{\mathcal{X}}
\newcommand{\E}{\mathcal{E}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\Y}{Y}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\,\mathrm{d}}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\Ran}{Ran}
\DeclareMathOperator{\Ker}{Ker}
\DeclareMathOperator{\supp}{supp}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\newcommand{\Hper}{H^1(\Y)}
\newcommand{\eps}{\varepsilon}
\providecommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}

\begin{document}

\title[Generic Morse property and spectral gap edges]{Generic Morse property of Bloch bands and nondegenerate spectral gap edges for periodic divergence-form operators}

\begin{abstract}
Let $L_A=-\operatorname{div}(A\nabla)$ act in $L^2(\R^d)$, $d\ge 2$, where $A$ is a real symmetric, uniformly positive definite matrix field that is periodic with respect to a fixed lattice and has Lipschitz entries. We prove two generic results, for $A$ in a residual subset of this coefficient space, both of which are reached from every coefficient by arbitrarily small smooth periodic perturbations. First, every critical point of every Bloch band at which the band eigenvalue is simple has a nondegenerate Hessian. Second, every edge of every bounded spectral gap is attained by exactly one band, the fiber eigenvalue is simple at every attaining quasimomentum, the Hessian is definite there, and the attaining set is a single orbit of time reversal $k\mapsto-k$: one time-reversal-invariant quasimomentum, or a pair $\pm k_0$. Since band functions are always even, this is optimal. Simplicity of the edges is supplied by a theorem of Sivaji Ganesh and Tewary. Nondegeneracy is proved by treating two classes of quasimomenta separately. Away from the $2^d$ time-reversal-invariant quasimomenta, a current identity and a matrix rigidity argument show that coefficient perturbations move the band gradient in every direction, so that a parametric transversality argument applies. At the time-reversal-invariant quasimomenta the Bloch function can be chosen real, and a suitable coefficient perturbation increases the band Hessian in every direction; the key ingredient is a rigidity lemma for two solutions of the same elliptic equation whose gradients are everywhere parallel, proved by a blow-up at a maximum of one of them. The reduction to a single orbit rests on a further rigidity statement: the tensor $\operatorname{Re}(\nabla\psi\otimes\overline{\nabla\psi})$ of a stationary Bloch wave determines its quasimomentum up to sign.
\end{abstract}


\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Background}

Let $\Gamma\subset\R^d$ be a lattice of full rank, $d\ge2$. A self-adjoint elliptic operator with $\Gamma$-periodic coefficients is unitarily equivalent, through the Floquet--Bloch transform, to a direct integral over the Brillouin torus of operators with compact resolvent; consequently its spectrum is the union of the ranges of the \emph{band functions}, the ordered eigenvalues of these fiber operators \cite[\S XIII.16]{RS78}, \cite{Kuc93}, \cite{Kuc16}. The bounded components of the complement of the spectrum are the \emph{spectral gaps}, and their endpoints are the \emph{spectral edges}. The local structure of the band functions at the edges governs a wide range of phenomena: effective masses, the asymptotics of Green's functions near the edges \cite{KP07,KR12}, homogenization at the edges of internal gaps \cite{Bir04,SGT20}, and Anderson localization near internal edges for random perturbations \cite{Ves02}. Many of these results assume that each edge is attained by a single band, at isolated quasimomenta, and that the band function has a nondegenerate Hessian there.

That this holds for generic periodic operators is a well-known conjecture, sometimes called the spectral edge conjecture; see \cite{Kuc16}, \cite[Conjecture~8.5]{Kuc23} and \cite{DKS20}. In dimension one it holds for every operator \cite[Chapter~2]{Eas73}, \cite[Chapter~1]{BES13}. At the bottom of the spectrum it holds for every periodic Schr\"odinger operator \cite{KS87} and for every operator of the form considered here, for which the Hessian of the first band at the origin equals twice the homogenized matrix \cite{CV97,BS04}. For internal edges the conjecture is more delicate: Klopp and Ralston proved that edges are generically attained by a single band \cite{KR00}, Filonov and Kachkovskiy proved that in dimension two the extrema of a band function are attained at finitely many quasimomenta for a wide class of operators \cite{FK18}, and nondegeneracy has been studied perturbatively \cite{PS17}; see also \cite{CdV91}. For discrete periodic operators and quantum graphs, degenerate edges can occur in a stable way \cite{BK20,DKS20}. Recently Tao and Yang proved the full conjecture for periodic Schr\"odinger operators $-\Delta+V$ under perturbations of a bounded potential $V$ \cite{TY26}. A related generic property is the absence of flat bands, that is, of eigenvalues of infinite multiplicity, which is equivalent to absolute continuity of the spectrum \cite{Kuc16}. For operators $-\operatorname{div}(A\nabla)+V$ with bounded measurable $A$, Fu and Huang proved that flat bands are absent for generic $A$, both in the $L^\infty$ topology and in every $C^m$ topology \cite{FH26}. For an individual coefficient of low regularity this property can fail: Filonov constructed an elliptic operator in divergence form with nonsmooth coefficients that has a compactly supported eigenfunction \cite{Fil01}, and Fu and Huang adapted this construction to periodic coefficients \cite[Appendix~A.1]{FH26}.

In this paper we prove the analogous statement for divergence-form operators
\begin{equation}\label{eq:LA}
L_A=-\operatorname{div}(A(x)\nabla)
\end{equation}
under perturbations of the matrix field $A$. For such operators generic simplicity of the edges was established by Sivaji Ganesh and Tewary \cite[Theorem~1.4]{SGT20}, who adapted the method of Klopp and Ralston; the regularity class in their theorem is the class of Lipschitz coefficients, which is also the natural class for the unique continuation property that we use repeatedly. Indeed, strong unique continuation holds for divergence-form equations with Lipschitz principal coefficients \cite{AKS62,GL86,GL87} and may fail for H\"older continuous coefficients when $d\ge3$ \cite{Pli63,Mil74}; in that regime even compactly supported eigenfunctions can occur \cite{Fil01}.

\subsection{Setting and main result}\label{subsec:setting}

Let $\Y=\R^d/\Gamma$ be the torus of periods, and identify functions on $\Y$ with $\Gamma$-periodic functions on $\R^d$. Let $\Sym$ denote the space of real symmetric $d\times d$ matrices, with the inner product $M:N=\tr(MN)$. Put
\begin{equation}\label{eq:X}
\X=W^{1,\infty}(\Y;\Sym),\qquad \norm{A}_{\X}=\norm{A}_{L^\infty}+\norm{\nabla A}_{L^\infty},
\end{equation}
and let $\E\subset\X$ be the set of uniformly positive definite fields, that is, of those $A\in\X$ for which there is $\alpha_A>0$ with
\begin{equation}\label{eq:ellipticity}
\alpha_A\abs{\xi}^2\le \xi\cdot A(x)\xi\le \beta_A\abs{\xi}^2\qquad\text{for a.e. }x\in\R^d\text{ and all }\xi\in\R^d,
\end{equation}
where $\beta_A=\norm{A}_{L^\infty}$. If $A\in\E$ and $\norm{A'-A}_{L^\infty}<\alpha_A/2$, then $A'$ satisfies \eqref{eq:ellipticity} with $\alpha_{A'}=\alpha_A/2$; hence $\E$ is open in the Banach space $\X$, and therefore $\E$ is a Baire space. Let $\F=C^\infty(\Y;\Sym)$ be the space of smooth periodic symmetric matrix fields with its Fr\'echet topology, given by the seminorms $\norm{B}_{C^j}$, $j\ge0$.

The dual lattice and the Brillouin torus are
\begin{equation}\label{eq:dual}
\Gamma^*=\{q\in\R^d: q\cdot\gamma\in2\pi\Z\text{ for all }\gamma\in\Gamma\},\qquad \Tstar=\R^d/\Gamma^*.
\end{equation}
For $A\in\E$ and $k\in\R^d$ let $L_A(k)$ be the self-adjoint operator in $L^2(\Y)$ associated with the form
\begin{equation}\label{eq:form}
a_{A,k}(v,w)=\int_\Y A\,(\nabla+ik)v\cdot\overline{(\nabla+ik)w}\dd x,\qquad v,w\in H^1(\Y),
\end{equation}
and let $\lambda_1(A,k)\le\lambda_2(A,k)\le\cdots$ be its eigenvalues, repeated according to multiplicity. These \emph{band functions} are $\Gamma^*$-periodic in $k$ (\cref{lem:fiber}), so we regard them as functions on $\Tstar$. The set
\begin{equation}\label{eq:TTR}
\TTR=\{k\in\Tstar: 2k\in\Gamma^*\}
\end{equation}
of \emph{time-reversal-invariant} quasimomenta consists of $2^d$ points.

\begin{definition}\label{def:gap}
A bounded open interval $(a,b)\subset\R\setminus\spec L_A$ with $a,b\in\spec L_A$ is a \emph{spectral gap} of $L_A$; its \emph{lower edge} is $a$ and its \emph{upper edge} is $b$. An edge $e$ is \emph{simple} if there is exactly one index $n$ such that $\lambda_n(A,k)=e$ for some $k\in\Tstar$. A simple edge $e$, attained by the band $\lambda_n$, is \emph{nondegenerate} if at every $k$ with $\lambda_n(A,k)=e$ the function $\lambda_n(A,\cdot)$ is smooth near $k$ and its Hessian is negative definite when $e$ is a lower edge and positive definite when $e$ is an upper edge.
\end{definition}

Since $\spec L_A\subset[0,\infty)$ and $0=\lambda_1(A,0)\in\spec L_A$ (\cref{lem:fiber}), every spectral gap lies in $(0,\infty)$; thus the bottom of the spectrum is not an edge in the sense of \cref{def:gap}. Our main results are the following.

\begin{maintheorem}\label{thm:main}
Let $d\ge2$. Let $\mathcal{G}$ be the set of $A\in\E$ such that, for every spectral gap $(a,b)$ of $L_A$, the following hold:
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{it:main1} each of $a$ and $b$ is simple, and the corresponding fiber eigenvalue is simple at every quasimomentum attaining it;
\item\label{it:main2} each of $a$ and $b$ is attained on a single time-reversal orbit: either at exactly one quasimomentum, which belongs to $\TTR$, or at exactly two quasimomenta $k_0$ and $-k_0$ with $k_0\notin\TTR$;
\item\label{it:main3} at every quasimomentum attaining $a$ the Hessian of the band attaining $a$ is negative definite, and at every quasimomentum attaining $b$ the Hessian of the band attaining $b$ is positive definite.
\end{enumerate}
Then $\mathcal{G}$ contains a dense $G_\delta$ subset of $\E$; that is, $\mathcal{G}$ is residual in $\E$. Moreover, for every $A\in\E$ the set $\{B\in\F: A+B\in\mathcal{G}\}$ contains a dense $G_\delta$ subset of the open set $\{B\in\F:A+B\in\E\}$ of the Fr\'echet space $\F$; in particular, for every $\eps>0$ and every $j\in\N$ there is $B\in\F$ with $\norm{B}_{C^j}<\eps$ and $A+B\in\mathcal{G}$.
\end{maintheorem}

Part~\ref{it:main2} is optimal: since $\lambda_n(A,-k)=\lambda_n(A,k)$ for every coefficient (\cref{lem:evenness}), an edge attained at $k_0\notin\TTR$ is also attained at $-k_0$. Theorem~A rests on the same perturbation arguments as the following generic Morse property, combined with generic simplicity of the edges and a separation argument for extremal values. We call $k$ a \emph{critical point} of $\lambda_n(A,\cdot)$ if $\lambda_n(A,k)$ is a simple eigenvalue of $L_A(k)$ and $\nabla_k\lambda_n(A,k)=0$; the band is then real analytic near $k$ (\cref{lem:analytic}), and the critical point is \emph{nondegenerate} if $D_k^2\lambda_n(A,k)$ is invertible.

\begin{theoremB}\label{thm:B}
Let $d\ge2$, and let $\mathcal G_{\mathrm M}$ be the set of $A\in\E$ such that, for every $n\ge1$, every critical point of $\lambda_n(A,\cdot)$ is nondegenerate. Then $\mathcal G_{\mathrm M}$ contains a dense $G_\delta$ subset of $\E$, and for every $A\in\E$ the set $\{B\in\F:A+B\in\mathcal G_{\mathrm M}\}$ contains a dense $G_\delta$ subset of $\{B\in\F:A+B\in\E\}$.
\end{theoremB}

Theorem~B applies to all critical points of simple bands, including saddle points and local extrema inside bands, and in particular to the critical points at $\TTR$, which are critical for every coefficient. Since a countable intersection of residual sets is residual, $\mathcal G\cap\mathcal G_{\mathrm M}$ is residual as well. The lattice $\Gamma$ is fixed throughout; in particular all perturbations preserve the periods.

\subsection{Strategy}

Part~\ref{it:main1} of Theorem~A is the theorem of Sivaji Ganesh and Tewary \cite{SGT20}, combined with an openness argument. The core of the paper is Theorem~B, which we prove by treating the two classes of quasimomenta separately; part~\ref{it:main3} of Theorem~A follows from it, and part~\ref{it:main2} requires one more rigidity argument.

At a quasimomentum $k_0\notin\TTR$ where a simple band is stationary, the Bloch wave $\psi=a+ib$ has real and imaginary parts with linearly independent gradients on some ball (\cref{lem:ranktwo}). The proof uses the \emph{Bloch current} $\omega=a\nabla b-b\nabla a$, which satisfies $\operatorname{div}(A\omega)=0$ and whose mean gives the group velocity. A rigidity calculation for rank-two matrices then shows that the first variation of the band gradient under coefficient perturbations is onto $\R^d$ (\cref{thm:transversality}). Consequently a parametric transversality argument makes all critical points of a simple band away from $\TTR$ nondegenerate after a small perturbation (\cref{lem:parametricMorse}).

At $k_0\in\TTR$ the band gradient vanishes for every coefficient, so first-order transversality is unavailable. Instead the Bloch function can be chosen real, and we show that the first variation of the Hessian contains a positive definite matrix (\cref{thm:positiveHessian}). By a separation argument in the finite-dimensional space $\Sym$ this reduces to the nonvanishing of a family of tensors (\cref{prop:cone}). Their vanishing would force two real solutions $u,h$ of $-\operatorname{div}(A\nabla f)=\lambda f$ to have parallel gradients everywhere, with $\nabla h=0$ wherever $\nabla u=0$. We prove that this forces $h$ to be a multiple of $u$ (\cref{prop:rigidity}): blowing up at a positive maximum of $u$, the gradient of $u$ becomes a nonzero linear field $-Hy$ by a recent result of Choi, Dong and Kim on the behaviour of solutions at critical points \cite{CDK26}, and the blow-up of $h-cu$ becomes a harmonic function whose gradient is parallel to $Hy$; an elementary argument then shows that such a harmonic function vanishes (\cref{lem:harmonic}).

Together these give nondegeneracy on every compact set on which a band is simple (\cref{prop:localMorse}), and a Baire category argument over countably many such sets yields Theorem~B.

To reduce the attaining set of an edge to a single time-reversal orbit we separate the values of a band at distinct critical points. Along a coefficient perturbation $A+tB$, a nondegenerate critical point $k_i$ moves analytically, and the derivative of the critical value is $\int_\Y B:G_A(k_i)\dd x$, where $G_A(k)=\Re(\nabla\psi\otimes\overline{\nabla\psi})$. It therefore suffices to show that $G_A(k_1)=G_A(k_2)$ forces $k_2=\pm k_1$ (\cref{prop:Gseparation}). Writing $G_A(k_i)=X_iX_i^T$ with $X_i$ the $d\times2$ matrix of the gradients of the real and imaginary parts of the Bloch waves, and using the rank-two property again, one finds that the second Bloch wave is, locally, a holomorphic or antiholomorphic function of the first with derivative of modulus one; hence it is $e^{i\theta}\psi_1$ or $e^{i\theta}\overline{\psi_1}$, and the Floquet conditions give $k_2=\pm k_1$.

Finally, a Baire category argument over countably many rational intervals inside gaps yields Theorem~A (\cref{sec:residual}). The argument of Tao and Yang for Schr\"odinger operators \cite{TY26} is organized differently: it reduces to the kernel of the Hessian and combines first- and second-order perturbations of the potential with a current identity and unique continuation. The class of perturbations used here consists of full symmetric matrix fields (\cref{rem:scalar}).

\subsection{Organization and notation}

\Cref{sec:prelim} collects the Floquet--Bloch reduction, elliptic regularity, unique continuation, the critical-point expansion and the analytic perturbation theory of simple bands. \Cref{sec:nonTR} proves first-order transversality away from $\TTR$, and \cref{sec:TR} proves second-order positivity at $\TTR$. \Cref{sec:Morse} assembles these into the generic Morse property and proves Theorem~B, \cref{sec:separation} separates extremal values modulo time reversal, and \cref{sec:residual} proves Theorem~A. \Cref{sec:remarks} contains complementary remarks. \Cref{app:blowup} proves the uniform estimates and the blow-up compactness used in \cref{sec:TR}, \cref{app:cone} proves the finite-dimensional separation lemma, and \cref{app:sard} proves the parametric transversality lemma.

For $\zeta,\xi\in\C^d$ we write $\zeta\cdot\xi=\sum_j\zeta_j\xi_j$ and $\abs{\zeta}^2=\zeta\cdot\overline\zeta$. For vectors $p,q\in\R^d$, $p\otimes q$ is the matrix $(p_iq_j)$, and $p\wedge q=0$ means that $p$ and $q$ are linearly dependent. The inner product of $L^2(\Y)$ is $\ip{v}{w}=\int_\Y v\overline w\dd x$, and $\abs{\Y}$ is the volume of a fundamental cell. Balls $B_r(x)$ are open, and $B_r=B_r(0)$. We write $D_k=\nabla+ik$. For $\eta\in\R^d$, $\partial_\eta$ denotes the derivative in the direction $\eta$ with respect to the quasimomentum. A matrix inequality $M>0$ (respectively $M\ge0$) means that $M$ is positive definite (respectively positive semidefinite).

\section{Preliminaries}\label{sec:prelim}

\subsection{Fiber operators and band functions}

\begin{lemma}\label{lem:fiber}
Let $A\in\E$, and write $\alpha=\alpha_A$ and $\beta=\beta_A$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:fiber-a} For every bounded set $K\subset\R^d$ there is $C_K\ge0$ such that for all $k\in K$ and $v\in\Hper$
\begin{equation}\label{eq:formbounds}
\tfrac{\alpha}{2}\norm{\nabla v}^2-C_K\norm{v}^2\le a_{A,k}(v,v)\le 2\beta\norm{\nabla v}^2+C_K\norm{v}^2 .
\end{equation}
Consequently $a_{A,k}$ is a closed nonnegative Hermitian form on $\Hper$, and $L_A(k)$ is a nonnegative self-adjoint operator with compact resolvent.
\item\label{it:fiber-b} The eigenvalues of $L_A(k)$ are given by the min--max formula
\begin{equation}\label{eq:minmax}
\lambda_n(A,k)=\min_{\substack{V\subset\Hper\\ \dim V=n}}\ \max_{v\in V\setminus\{0\}}\frac{a_{A,k}(v,v)}{\norm{v}^2}.
\end{equation}
\item\label{it:fiber-c} Let $\mu_n(k)$ be the $n$-th smallest element, counted with multiplicity, of the family $(\abs{k+m}^2)_{m\in\Gamma^*}$. Then $\alpha\mu_n(k)\le\lambda_n(A,k)\le\beta\mu_n(k)$ for all $n$ and $k$. In particular $\Lambda_n(A):=\sup_k\lambda_n(A,k)<\infty$ for every $n$, and $\inf_k\lambda_n(A,k)\to\infty$ as $n\to\infty$.
\item\label{it:fiber-d} For $m\in\Gamma^*$ and $k\in\R^d$ one has $\lambda_n(A,k+m)=\lambda_n(A,k)$ for all $n$.
\item\label{it:fiber-e} One has $\lambda_1(A,k)=0$ if and only if $k\in\Gamma^*$. In that case $0$ is a simple eigenvalue of $L_A(k)$, with eigenvectors $c\,e^{-ik\cdot x}$, $c\in\C$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:fiber-a} Since $\nabla v=D_kv-ikv$, the elementary inequality $\abs{\xi+\zeta}^2\le2\abs{\xi}^2+2\abs{\zeta}^2$ gives $\abs{\nabla v}^2\le 2\abs{D_kv}^2+2\abs{k}^2\abs{v}^2$ and $\abs{D_kv}^2\le2\abs{\nabla v}^2+2\abs{k}^2\abs{v}^2$ pointwise. Moreover, for $\zeta\in\C^d$ one has $A\zeta\cdot\overline\zeta=A\,\Re\zeta\cdot\Re\zeta+A\,\Im\zeta\cdot\Im\zeta$ because $A$ is real and symmetric, so \eqref{eq:ellipticity} yields $\alpha\abs{\zeta}^2\le A\zeta\cdot\overline\zeta\le\beta\abs{\zeta}^2$. Combining these inequalities and integrating over $\Y$, we obtain \eqref{eq:formbounds} with $C_K=2\beta\sup_{k\in K}\abs{k}^2$. Hence the norm $(a_{A,k}(v,v)+(C_K+1)\norm{v}^2)^{1/2}$ is equivalent to the norm of $\Hper$, so the form is closed on the complete space $\Hper$ and is nonnegative. Therefore $L_A(k)$ is a well-defined nonnegative self-adjoint operator \cite[Theorem~VI.2.1]{Kat95}. Finally, since the embedding $\Hper\hookrightarrow L^2(\Y)$ is compact by the Rellich theorem, the sets $\{v:\norm{v}\le1,\ a_{A,k}(v,v)\le c\}$ are compact in $L^2(\Y)$, and so $L_A(k)$ has compact resolvent \cite[Theorem~XIII.64]{RS78}.

\ref{it:fiber-b} This is the min--max principle for operators with compact resolvent, stated in terms of the form \cite[Theorem~XIII.2]{RS78}.

\ref{it:fiber-c} By the pointwise bounds in the proof of \ref{it:fiber-a}, $\alpha\int_\Y\abs{D_kv}^2\le a_{A,k}(v,v)\le\beta\int_\Y\abs{D_kv}^2$. The form $\int_\Y\abs{D_kv}^2$ belongs to $A=I$, whose fiber operator has the orthonormal eigenbasis $\abs{\Y}^{-1/2}e^{im\cdot x}$, $m\in\Gamma^*$, with eigenvalues $\abs{k+m}^2$. Hence \eqref{eq:minmax} gives $\alpha\mu_n(k)\le\lambda_n(A,k)\le\beta\mu_n(k)$. Next, the number of $m\in\Gamma^*$ with $\abs{k+m}\le R$ is bounded by a constant $N(R)$ independent of $k$, because $\Gamma^*$ is a lattice. Consequently $\mu_n(k)>R^2$ for all $k$ whenever $n>N(R)$, which proves $\inf_k\lambda_n(A,k)\to\infty$. Similarly, $\mu_n$ is bounded on a fundamental cell of $\Gamma^*$, and $\mu_n$ is $\Gamma^*$-periodic, so $\Lambda_n(A)<\infty$.

\ref{it:fiber-d} Since $m\in\Gamma^*$, the multiplication operator $(U_mv)(x)=e^{-im\cdot x}v(x)$ is unitary on $L^2(\Y)$ and maps $\Hper$ onto itself. Moreover $D_{k+m}(U_mv)=U_m(D_kv)$, hence $a_{A,k+m}(U_mv,U_mw)=a_{A,k}(v,w)$. Therefore $L_A(k+m)=U_mL_A(k)U_m^{-1}$, and the two operators have the same eigenvalues.

\ref{it:fiber-e} By \ref{it:fiber-a}, $\lambda_1(A,k)\ge0$. Suppose that $a_{A,k}(v,v)=0$ for some $v\ne0$. Then $D_kv=0$ almost everywhere, because $A\zeta\cdot\overline\zeta\ge\alpha\abs{\zeta}^2$. Hence $\nabla(e^{ik\cdot x}v)=e^{ik\cdot x}D_kv=0$ in the sense of distributions on the connected set $\R^d$, so $e^{ik\cdot x}v=c$ for a constant $c\ne0$. Since $v$ is $\Gamma$-periodic, it follows that $e^{-ik\cdot\gamma}=1$ for all $\gamma\in\Gamma$, that is, $k\in\Gamma^*$. Conversely, if $k\in\Gamma^*$, then $e^{-ik\cdot x}$ is periodic and satisfies $D_k e^{-ik\cdot x}=0$. Thus the kernel of $L_A(k)$ is the one-dimensional space spanned by $e^{-ik\cdot x}$ when $k\in\Gamma^*$, and it is trivial otherwise.
\end{proof}

\begin{lemma}\label{lem:continuity}
Let $A\in\E$ and $n\ge1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:cont-a} If $A'\in\E$ and $\norm{A'-A}_{L^\infty}\le\delta<\alpha_A$, then $(1-\delta/\alpha_A)\lambda_n(A,k)\le\lambda_n(A',k)\le(1+\delta/\alpha_A)\lambda_n(A,k)$ for all $k$.
\item\label{it:cont-b} If $\abs{k-q}\le1$, then $\abs{\lambda_n(A,k)-\lambda_n(A,q)}\le\abs{k-q}\,(\Lambda_n(A)+2\beta_A)$.
\item\label{it:cont-c} Consequently $(A,k)\mapsto\lambda_n(A,k)$ is continuous on $\E\times\Tstar$, and $\sup_k\abs{\lambda_n(A',k)-\lambda_n(A,k)}\to0$ as $\norm{A'-A}_{L^\infty}\to0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:cont-a} For $\zeta\in\C^d$ we have $\abs{(A'-A)\zeta\cdot\overline\zeta}\le\delta\abs{\zeta}^2\le(\delta/\alpha_A)A\zeta\cdot\overline\zeta$. Integrating with $\zeta=D_kv$, we find $(1-\delta/\alpha_A)a_{A,k}(v,v)\le a_{A',k}(v,v)\le(1+\delta/\alpha_A)a_{A,k}(v,v)$ for every $v\in\Hper$. Hence the same inequalities hold between the Rayleigh quotients, and \eqref{eq:minmax} transfers them to the eigenvalues.

\ref{it:cont-b} Write $D_kv=D_qv+i(k-q)v$. For $\eps\in(0,1]$, the Cauchy--Schwarz inequality for the nonnegative form $A\zeta\cdot\overline\xi$ gives $A(\zeta+\xi)\cdot\overline{(\zeta+\xi)}\le(1+\eps)A\zeta\cdot\overline\zeta+(1+\eps^{-1})A\xi\cdot\overline\xi$. Therefore
\[
a_{A,k}(v,v)\le(1+\eps)a_{A,q}(v,v)+(1+\eps^{-1})\beta_A\abs{k-q}^2\norm{v}^2 ,
\]
and \eqref{eq:minmax} yields $\lambda_n(A,k)\le(1+\eps)\lambda_n(A,q)+(1+\eps^{-1})\beta_A\abs{k-q}^2$. Choosing $\eps=\abs{k-q}$ when $k\ne q$, we obtain $\lambda_n(A,k)-\lambda_n(A,q)\le\abs{k-q}\Lambda_n(A)+\beta_A(\abs{k-q}^2+\abs{k-q})\le\abs{k-q}(\Lambda_n(A)+2\beta_A)$. Exchanging $k$ and $q$ proves the claim.

\ref{it:cont-c} By \ref{it:cont-a} and \ref{it:cont-b}, for $\norm{A'-A}_{L^\infty}\le\delta<\alpha_A$ and $\abs{k'-k}\le1$,
\[
\abs{\lambda_n(A',k')-\lambda_n(A,k)}\le\tfrac{\delta}{\alpha_A}\Lambda_n(A)+\abs{k'-k}(\Lambda_n(A)+2\beta_A).
\]
The right-hand side tends to zero as $(A',k')\to(A,k)$, uniformly in $k$; this proves both assertions, since the $\X$-topology is finer than the $L^\infty$-topology and \cref{lem:fiber}\ref{it:fiber-d} allows us to work on $\Tstar$.
\end{proof}

The following description of the spectrum is the basic result of Floquet--Bloch theory; see \cite[\S XIII.16]{RS78}, \cite[Chapter~4]{Kuc93}, \cite[\S4--5]{Kuc16}, and, for the present divergence-form operators, \cite[\S1]{SGT20}.

\begin{proposition}\label{prop:spectrum}
For every $A\in\E$, $\spec L_A=\bigcup_{n\ge1}\lambda_n(A,\Tstar)$. Each set $\lambda_n(A,\Tstar)$ is a compact interval, and every bounded subset of $\R$ meets only finitely many of these intervals.
\end{proposition}

The last two assertions follow from \cref{lem:continuity}\ref{it:cont-b}, the connectedness and compactness of $\Tstar$, and \cref{lem:fiber}\ref{it:fiber-c}.

\subsection{Elliptic regularity, unique continuation and critical points}

\begin{proposition}[Interior regularity]\label{prop:regularity}
Let $\Omega\subset\R^d$ be open, let $A\in W^{1,\infty}_{\mathrm{loc}}(\Omega;\Sym)$ be uniformly positive definite on every compact subset of $\Omega$, let $c\in\R$ and $g\in L^\infty_{\mathrm{loc}}(\Omega;\C)$, and let $f\in H^1_{\mathrm{loc}}(\Omega;\C)$ be a weak solution of
\begin{equation}\label{eq:inhom}
\operatorname{div}(A\nabla f)+cf=g\quad\text{in }\Omega .
\end{equation}
Then $f\in W^{2,p}_{\mathrm{loc}}(\Omega)$ for every $p<\infty$, and $A:D^2f+(\operatorname{div}A)\cdot\nabla f+cf=g$ almost everywhere, where $(\operatorname{div}A)_j=\sum_i\partial_iA_{ij}$. In particular $f\in C^{1,\theta}_{\mathrm{loc}}(\Omega)$ for every $\theta\in(0,1)$.
\end{proposition}

\begin{proof}
Since $A$ and $c$ are real, the real and imaginary parts of $f$ solve \eqref{eq:inhom} with $g$ replaced by $\Re g$ and $\Im g$; hence we may assume that $f$ and $g$ are real. Fix open sets $\Omega''\Subset\Omega'\Subset\Omega$. Since the coefficients are Lipschitz on $\Omega'$, the difference-quotient theorem \cite[Theorem~8.8]{GT01} gives $f\in W^{2,2}(\Omega'')$. Consequently $A\nabla f\in W^{1,1}(\Omega'')$ and the product rule gives $\partial_i(A_{ij}\partial_jf)=(\partial_iA_{ij})\partial_jf+A_{ij}\partial_{ij}f$, so the equation holds almost everywhere in the stated nondivergence form. In that form the leading coefficients $A_{ij}$ are continuous, the first-order coefficients $(\operatorname{div}A)_j$ and the zeroth-order coefficient $c$ are bounded, and the right-hand side $g$ lies in $L^q(\Omega'')$ for every $q<\infty$. Therefore \cite[Lemma~9.16]{GT01} upgrades $f\in W^{2,2}(\Omega'')$ to $f\in W^{2,q}_{\mathrm{loc}}(\Omega'')$ for every $q<\infty$. Since $\Omega''$ was arbitrary, $f\in W^{2,p}_{\mathrm{loc}}(\Omega)$ for every $p<\infty$. Finally, the Sobolev embedding $W^{2,p}(B)\hookrightarrow C^{1,1-d/p}(\overline B)$ on balls, valid for $p>d$ \cite[Theorem~7.26]{GT01}, gives $f\in C^{1,\theta}_{\mathrm{loc}}$ for every $\theta\in(0,1)$.
\end{proof}

\begin{theorem}[Unique continuation; \cite{AKS62,GL86,GL87}]\label{thm:UCP}
Let $\Omega\subset\R^d$ be open and connected, let $A$ be as in \cref{prop:regularity}, let $c\in\R$, and let $f\in H^1_{\mathrm{loc}}(\Omega)$ be a real weak solution of $\operatorname{div}(A\nabla f)+cf=0$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $f$ vanishes to infinite order at some $x_0\in\Omega$, in the sense that $\int_{B_\rho(x_0)}f^2\dd x=O(\rho^N)$ as $\rho\downarrow0$ for every $N\in\N$, then $f\equiv0$ in $\Omega$.
\item If $f$ vanishes on a nonempty open subset of $\Omega$, then $f\equiv0$ in $\Omega$.
\end{enumerate}
The same conclusions hold for complex solutions, by applying them to the real and imaginary parts.
\end{theorem}

Part (a) is the strong unique continuation property for divergence-form operators with Lipschitz principal coefficients, proved by Aronszajn, Krzywicki and Szarski \cite{AKS62} and, by the frequency-function method, by Garofalo and Lin \cite{GL86,GL87}; part (b) is an immediate consequence of part (a). Lipschitz regularity of $A$ cannot be replaced by H\"older regularity when $d\ge3$ \cite{Pli63,Mil74}.

\begin{theorem}[Second-order expansion at critical points]\label{thm:CDK}
Let $\Omega$, $A$ and $c$ be as in \cref{thm:UCP}, let $u\in H^1_{\mathrm{loc}}(\Omega)$ be a real weak solution of $\operatorname{div}(A\nabla u)+cu=0$, and let $x_0\in\Omega$ satisfy $\nabla u(x_0)=0$. Then there is a real symmetric matrix $D^2u(x_0)$ such that
\begin{equation}\label{eq:CDK}
\lim_{r\downarrow0}\ \sup_{0<\abs{x-x_0}\le r}\frac{\abs{\nabla u(x)-D^2u(x_0)(x-x_0)}}{\abs{x-x_0}}=0 .
\end{equation}
\end{theorem}

\begin{proof}
By \cref{prop:regularity}, $u\in C^1_{\mathrm{loc}}(\Omega)$. Choose a ball $B\Subset\Omega$ centred at $x_0$. Since $A$ is Lipschitz on $B$, its $L^1$-mean oscillation on balls of radius $s$ is at most a constant times $s$, so $A$ is of Dini mean oscillation on $B$. Moreover, the zeroth-order coefficient $c$ is constant, there is no first-order term, and the right-hand side vanishes. Hence all hypotheses of \cite[Theorem~1.1]{CDK26}, which concerns $\operatorname{div}(A\nabla u)+\mathbf b\cdot\nabla u+cu=f$ with $A$, $c$ and $f$ of Dini mean oscillation and $\mathbf b\in L^p$ for some $p>d$, are satisfied with $\mathbf b=0$ and $f=0$. That theorem asserts that $\nabla u$ is differentiable at every point where it vanishes; therefore there is a matrix $H_0$ with $\nabla u(x)=H_0(x-x_0)+o(\abs{x-x_0})$, which is \eqref{eq:CDK} with $D^2u(x_0)=H_0$.

It remains to show that $H_0$ is symmetric. Fix $v,w\in\R^d$, and for small $s>0$ put
\[
\Delta(s)=u(x_0+sv+sw)-u(x_0+sv)-u(x_0+sw)+u(x_0).
\]
Applying the mean value theorem to $\phi(\sigma)=u(x_0+sv+\sigma w)-u(x_0+\sigma w)$ on $[0,s]$, we find $\vartheta\in(0,1)$ with
\[
\Delta(s)=s\,\big(\nabla u(x_0+sv+\vartheta sw)-\nabla u(x_0+\vartheta sw)\big)\cdot w .
\]
By the expansion of $\nabla u$ at $x_0$, the right-hand side equals $s\,(H_0(sv+\vartheta sw)-H_0(\vartheta sw))\cdot w+o(s^2)=s^2\,H_0v\cdot w+o(s^2)$. Since $\Delta(s)$ is symmetric in $v$ and $w$, it follows that $H_0v\cdot w=H_0w\cdot v$. Thus $H_0$ is symmetric.
\end{proof}

\subsection{Simple branches}

\begin{lemma}\label{lem:analytic}
Let $A_0\in\E$, $k_0\in\R^d$, and suppose that $\lambda_0=\lambda_n(A_0,k_0)$ is a simple eigenvalue of $L_{A_0}(k_0)$. Then there are $\delta>0$ and a constant $c_0>0$ with the following properties, where $\mathcal V=\{(A,k)\in\E\times\R^d:\norm{A-A_0}_{L^\infty}<\delta,\ \abs{k-k_0}<\delta\}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:an-a} For $(A,k)\in\mathcal V$ the eigenvalue $\lambda_n(A,k)$ is simple, and
\[
\operatorname{dist}\big(\lambda_n(A,k),\,\spec L_A(k)\setminus\{\lambda_n(A,k)\}\big)\ge c_0 .
\]
\item\label{it:an-b} For every $A$ with $(A,k_0)\in\mathcal V$ and all $B_1,\dots,B_N\in L^\infty(\Y;\Sym)$, the map $(t,k)\mapsto\lambda_n(A+\sum_jt_jB_j,k)$ is real analytic on a neighbourhood of $(0,k_0)$ in $\R^N\times\R^d$, and there is a real-analytic map $(t,k)\mapsto u(t,k)\in\Hper$ such that $u(t,k)$ is a normalized eigenvector of $L_{A+\sum t_jB_j}(k)$ for $\lambda_n(A+\sum t_jB_j,k)$.
\item\label{it:an-c} For every multi-index $\nu$, the derivative $\partial_k^\nu\lambda_n(A,k)$ is a continuous function of $(A,k)\in\mathcal V$, where $A$ carries the $L^\infty$-topology.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $H^{-1}(\Y)$ be the space of bounded antilinear functionals on $\Hper$, and let $\iota:\Hper\to H^{-1}(\Y)$ be the map $\iota v=\ip{v}{\cdot}$; by the Rellich theorem and duality, $\iota$ is compact. For $\kappa\in\C^d$ and $A\in L^\infty(\Y;\Sym)$ consider the bounded sesquilinear form
\[
a_{A,\kappa}(v,w)=\int_\Y A(\nabla+i\kappa)v\cdot\overline{(\nabla+i\overline\kappa)w}\dd x
\]
on $\Hper$, which coincides with \eqref{eq:form} when $\kappa$ is real, and let $T_{A,\kappa}:\Hper\to H^{-1}(\Y)$ be defined by $(T_{A,\kappa}v)(w)=a_{A,\kappa}(v,w)$. The form is affine in $A$ and polynomial in $\kappa$; writing $\nabla+i\kappa=(\nabla+ik_0)+i(\kappa-k_0)$ and using the Cauchy--Schwarz inequality, we obtain a constant $C_1$, depending only on $\beta_{A_0}$ and $\abs{k_0}$, such that
\begin{equation}\label{eq:Tdiff}
\norm{T_{A,\kappa}-T_{A_0,k_0}}_{\Hper\to H^{-1}}\le C_1\big(\norm{A-A_0}_{L^\infty}+\abs{\kappa-k_0}\big)\qquad\text{whenever }\abs{\kappa-k_0}\le1 .
\end{equation}

We first show that $T_{A_0,k_0}-z\iota$ is invertible for every $z\in\C\setminus\spec L_{A_0}(k_0)$. By \eqref{eq:formbounds}, the operator $T_{A_0,k_0}+C\iota$ is coercive for a suitable $C>0$, hence invertible by the Lax--Milgram lemma; write $R$ for its inverse. Then $T_{A_0,k_0}-z\iota=(T_{A_0,k_0}+C\iota)(I-(z+C)R\iota)$, and $R\iota$ is compact on $\Hper$. Consequently $T_{A_0,k_0}-z\iota$ is a Fredholm operator of index zero, and it is injective because $z$ is not an eigenvalue; hence it is invertible.

Let $g=\operatorname{dist}(\lambda_0,\spec L_{A_0}(k_0)\setminus\{\lambda_0\})>0$ and let $\mathcal C$ be the circle $\abs{z-\lambda_0}=g/2$. Since $z\mapsto(T_{A_0,k_0}-z\iota)^{-1}$ is continuous on the compact set $\mathcal C$, it is bounded there by some $M<\infty$. By \eqref{eq:Tdiff} and the Neumann series, $(T_{A,\kappa}-z\iota)^{-1}$ exists, is bounded by $2M$, and depends analytically on $(\kappa,z)$ and on any finite number of real or complex parameters entering $A$ affinely, provided $\norm{A-A_0}_{L^\infty}+\abs{\kappa-k_0}<(2C_1M)^{-1}$ and $z\in\mathcal C$. Hence the Riesz projection
\[
P(A,\kappa)=-\frac{1}{2\pi i}\oint_{\mathcal C}(T_{A,\kappa}-z\iota)^{-1}\iota\dd z
\]
is well defined on $\Hper$ and depends analytically on these parameters. For real $\kappa=k$ it is the spectral projection of $L_A(k)$ onto the eigenvalues enclosed by $\mathcal C$ \cite[\S III.6.4]{Kat95}. Moreover $\norm{P(A,\kappa)-P(A_0,k_0)}\le C_2(\norm{A-A_0}_{L^\infty}+\abs{\kappa-k_0})$, and two projections at distance less than $1$ have the same rank \cite[\S I.4.6]{Kat95}; therefore $P(A,\kappa)$ has rank one after a further reduction of the neighbourhood.

\ref{it:an-a} By the previous paragraph, for $(A,k)$ near $(A_0,k_0)$ exactly one eigenvalue of $L_A(k)$, counted with multiplicity, lies inside $\mathcal C$. By \cref{lem:continuity}, after shrinking the neighbourhood, $\lambda_{n-1}(A,k)<\lambda_0-g/2$ (if $n\ge2$) and $\lambda_{n+1}(A,k)>\lambda_0+g/2$, while $\abs{\lambda_n(A,k)-\lambda_0}<g/4$. Consequently the eigenvalue inside $\mathcal C$ is $\lambda_n(A,k)$, it is simple, and the remaining spectrum lies at distance at least $c_0=g/4$ from it.

\ref{it:an-b} Let $u_0$ be a normalized eigenvector of $L_{A_0}(k_0)$ for $\lambda_0$. For real $(A,k)$ near $(A_0,k_0)$, $P(A,k)=\ip{\cdot}{\varphi}\varphi$ for a normalized eigenvector $\varphi$, and $-\frac1{2\pi i}\oint_{\mathcal C}z(T_{A,k}-z\iota)^{-1}\iota\dd z=\lambda_n(A,k)P(A,k)$. Therefore
\[
\lambda_n(A,k)=\frac{-\frac1{2\pi i}\oint_{\mathcal C}z\,\ip{(T_{A,k}-z\iota)^{-1}\iota u_0}{u_0}\dd z}{\ip{P(A,k)u_0}{u_0}} ,
\]
where the denominator is close to $\ip{u_0}{u_0}=1$. Both numerator and denominator extend analytically to complex parameters, so $\lambda_n(A+\sum t_jB_j,k)$ is real analytic in $(t,k)$. Furthermore $w(t,k)=P(A+\sum t_jB_j,k)u_0$ is real analytic and nonzero, so $\norm{w}^2$ is a positive real-analytic function and $u=w/\norm{w}$ is a real-analytic normalized eigenvector.

\ref{it:an-c} Fix a closed complex polydisk $\overline D$ centred at $k_0$ inside the region where the above construction applies uniformly for all $A$ with $(A,k_0)\in\mathcal V$, after shrinking $\delta$. The formula in \ref{it:an-b} defines $\lambda_n(A,\kappa)$ for $\kappa\in\overline D$, holomorphic in $\kappa$; moreover, since the resolvents depend continuously on $(A,\kappa)$ uniformly for $z\in\mathcal C$, the map $(A,\kappa)\mapsto\lambda_n(A,\kappa)$ is continuous and bounded on its domain. Hence, by the Cauchy integral formula on a product of circles of radius $\rho$ inside $D$, $\partial_k^\nu\lambda_n(A,k)$ is given, for $k$ in a smaller polydisk, by an integral of $\lambda_n(A,\cdot)$ against a kernel depending continuously on $k$, and it is therefore continuous in $(A,k)$.
\end{proof}

\subsection{Bloch waves, the coefficient derivative and the current}

Let $\lambda=\lambda_n(A,k)$ be simple, and let $u\in\Hper$ be a normalized eigenvector. The function
\begin{equation}\label{eq:blochwave}
\psi(x)=e^{ik\cdot x}u(x)
\end{equation}
is the corresponding \emph{Bloch wave}. It satisfies $\psi(x+\gamma)=e^{ik\cdot\gamma}\psi(x)$ for $\gamma\in\Gamma$, $\int_\Y\abs{\psi}^2\dd x=1$, and $\nabla\psi=e^{ik\cdot x}D_ku$. Since $u$ is unique up to a unimodular factor, the quantities $\abs{\psi}^2$, $\overline\psi\nabla\psi$ and $\nabla\psi\otimes\overline{\nabla\psi}$ are $\Gamma$-periodic and independent of the choice of $u$.

\begin{lemma}\label{lem:blochsolution}
Every Bloch wave $\psi$ as above is a weak solution of $-\operatorname{div}(A\nabla\psi)=\lambda\psi$ in $\R^d$. Consequently $\psi\in C^{1,\theta}_{\mathrm{loc}}(\R^d)$ for every $\theta\in(0,1)$.
\end{lemma}

\begin{proof}
Let $\varphi\in C_c^\infty(\R^d)$ and put $\varphi_k=e^{-ik\cdot x}\varphi$, so that $e^{-ik\cdot x}\nabla\varphi=D_k\varphi_k$. Let $\Phi(x)=\sum_{\gamma\in\Gamma}\varphi_k(x+\gamma)$, a finite sum on every compact set; thus $\Phi\in C^\infty(\Y)$. Since $u$ and $D_ku$ are periodic, unfolding the integral over $\R^d$ into a sum over translates of a fundamental cell gives
\[
\int_{\R^d}A\nabla\psi\cdot\overline{\nabla\varphi}\dd x=\int_{\R^d}AD_ku\cdot\overline{D_k\varphi_k}\dd x=a_{A,k}(u,\Phi)=\lambda\ip{u}{\Phi}=\lambda\int_{\R^d}u\,\overline{\varphi_k}\dd x=\lambda\int_{\R^d}\psi\overline\varphi\dd x .
\]
This is the weak form of the equation. The regularity then follows from \cref{prop:regularity} with $g=0$.
\end{proof}

\begin{lemma}[Coefficient derivative]\label{lem:HF}
Let $\lambda_n(A,k)$ be simple with Bloch wave $\psi$, and define the matrix field
\begin{equation}\label{eq:G}
G_A(k,x)=\Re\big(\nabla\psi(x)\otimes\overline{\nabla\psi(x)}\big)=\Re\big(D_ku(x)\otimes\overline{D_ku(x)}\big).
\end{equation}
Then $G_A(k,\cdot)$ is a continuous, $\Gamma$-periodic, real symmetric matrix field, and for every $B\in L^\infty(\Y;\Sym)$
\begin{equation}\label{eq:HF}
F_B(k):=\frac{\partial}{\partial t}\lambda_n(A+tB,k)\Big|_{t=0}=\int_\Y B:G_A(k,x)\dd x .
\end{equation}
Moreover $k\mapsto G_A(k,\cdot)\in L^1(\Y;\Sym)$ is real analytic near every $k$ at which $\lambda_n(A,\cdot)$ is simple, and for every multi-index $\nu$
\begin{equation}\label{eq:HFderiv}
\frac{\partial}{\partial t}\partial_k^\nu\lambda_n(A+tB,k)\Big|_{t=0}=\partial_k^\nu F_B(k)=\int_\Y B:\partial_k^\nu G_A(k,x)\dd x .
\end{equation}
\end{lemma}

\begin{proof}
For $\zeta\in\C^d$ and real symmetric $B$, the imaginary part of $\zeta\otimes\overline\zeta$ is antisymmetric, so $B\zeta\cdot\overline\zeta=B:\Re(\zeta\otimes\overline\zeta)$; moreover $\Re(\zeta\otimes\overline\zeta)$ is real symmetric. Continuity and periodicity of $G_A$ follow from \cref{lem:blochsolution} and the periodicity of $D_ku$. By \cref{lem:analytic}\ref{it:an-b} with $N=1$, there is a real-analytic family $t\mapsto u(t)\in\Hper$ of normalized eigenvectors of $L_{A+tB}(k)$ with $u(0)=u$ (take $u_0=u$ in that proof). Since $\lambda_n(A+tB,k)=a_{A+tB,k}(u(t),u(t))$ and $a_{A+tB,k}=a_{A,k}+t\int_\Y BD_k\cdot\overline{D_k\,\cdot}$, the product rule gives, with $\dot u=u'(0)$,
\[
F_B(k)=\int_\Y BD_ku\cdot\overline{D_ku}\dd x+2\Re a_{A,k}(\dot u,u).
\]
Next, $a_{A,k}(\dot u,u)=\overline{a_{A,k}(u,\dot u)}=\overline{\lambda\ip{u}{\dot u}}=\lambda\ip{\dot u}{u}$, and therefore
\[
2\Re a_{A,k}(\dot u,u)=\lambda\,\frac{\mathrm d}{\mathrm dt}\norm{u(t)}^2\Big|_{t=0}=0 .
\] Hence \eqref{eq:HF} follows from the first sentence of the proof. Finally, $k\mapsto D_ku(k)\in L^2(\Y;\C^d)$ is real analytic by \cref{lem:analytic}\ref{it:an-b}, so the pointwise product \eqref{eq:G} is real analytic as an $L^1$-valued map. Consequently \eqref{eq:HF}, which holds for all $k$ near a given point, may be differentiated under the integral sign; and the derivatives in $t$ and $k$ commute because $\lambda_n(A+tB,k)$ is jointly real analytic.
\end{proof}

In computations we shall use the physical gauge: if $k\mapsto u(k)$ is real analytic, then for every bounded open $\Omega\subset\R^d$ the map $k\mapsto\psi(k)|_\Omega\in H^1(\Omega)$ is real analytic, because multiplication by $e^{ik\cdot x}$ is an analytic family of bounded operators on $H^1(\Omega)$. Therefore derivatives of $G_A$ in $k$ may be computed pointwise from derivatives of $\nabla\psi(k)$.

\begin{lemma}[Bloch current]\label{lem:current}
Let $\lambda_n(A,k)$ be simple with Bloch wave $\psi=a+ib$, and define the \emph{Bloch current}
\begin{equation}\label{eq:current}
\omega=a\nabla b-b\nabla a=\Im(\overline\psi\nabla\psi).
\end{equation}
Then $\omega$ is continuous and $\Gamma$-periodic, and
\begin{align}
\int_\Y A\omega\cdot\nabla\phi\dd x&=0\qquad\text{for every }\phi\in\Hper, \label{eq:divfree}\\
\nabla_k\lambda_n(A,k)&=2\int_\Y A\omega\dd x. \label{eq:groupvelocity}
\end{align}
\end{lemma}

\begin{proof}
Periodicity follows from the remark preceding \cref{lem:blochsolution}, and continuity from \cref{lem:blochsolution}. Since $A$ and $\lambda$ are real, $a$ and $b$ are real $C^1$ weak solutions of $-\operatorname{div}(A\nabla f)=\lambda f$. Let $\varphi\in C_c^\infty(\R^d)$. Testing the equation for $b$ with $a\varphi$ and the equation for $a$ with $b\varphi$, both of which are admissible since they are Lipschitz with compact support, we get
\[
\int A\nabla b\cdot(\varphi\nabla a+a\nabla\varphi)\dd x=\lambda\int ab\varphi\dd x=\int A\nabla a\cdot(\varphi\nabla b+b\nabla\varphi)\dd x .
\]
Since $A$ is symmetric, $A\nabla b\cdot\nabla a=A\nabla a\cdot\nabla b$; subtracting therefore yields $\int_{\R^d}A\omega\cdot\nabla\varphi\dd x=0$. To pass to periodic test functions, choose $\chi\in C_c^\infty(\R^d)$ with $\sum_{\gamma\in\Gamma}\chi(x+\gamma)=1$; such a $\chi$ is obtained by dividing a nonnegative bump that is positive on the closure of a fundamental cell by its periodization. Then $\sum_\gamma\nabla\chi(x+\gamma)=0$. Hence, for $\phi\in C^\infty(\Y)$, unfolding the integral as in the proof of \cref{lem:blochsolution} gives
\[
0=\int_{\R^d}A\omega\cdot\nabla(\chi\phi)\dd x=\int_\Y A\omega\cdot\Big(\phi\sum_\gamma\nabla\chi(\cdot+\gamma)+\nabla\phi\sum_\gamma\chi(\cdot+\gamma)\Big)\dd x=\int_\Y A\omega\cdot\nabla\phi\dd x .
\]
By density of $C^\infty(\Y)$ in $\Hper$, this proves \eqref{eq:divfree}.

For \eqref{eq:groupvelocity}, let $k\mapsto u(k)$ be a real-analytic family of normalized eigenvectors (\cref{lem:analytic}). Since $\lambda_n(A,k)=a_{A,k}(u(k),u(k))$ and $\partial_\eta(D_ku)=i\eta u+D_k\partial_\eta u$, we obtain
\[
\partial_\eta\lambda_n(A,k)=2\Re\int_\Y A(i\eta u)\cdot\overline{D_ku}\dd x+2\Re a_{A,k}(\partial_\eta u,u).
\]
As in the proof of \cref{lem:HF}, the second term equals $\lambda\,\partial_\eta\norm{u}^2=0$. Moreover $A(i\eta u)\cdot\overline{D_ku}=\eta\cdot A\big(iu\overline{D_ku}\big)$, and $\Re(iu\overline{D_ku})=\Im(\overline uD_ku)=\Im(\overline\psi\nabla\psi)=\omega$, since $\overline\psi\nabla\psi=\overline u\,D_ku$. Therefore $\partial_\eta\lambda_n(A,k)=2\eta\cdot\int_\Y A\omega\dd x$ for every $\eta\in\R^d$, which is \eqref{eq:groupvelocity}.
\end{proof}

\section{First-order transversality away from time-reversal points}\label{sec:nonTR}

Throughout this section, $\pi:\R^d\to\Y$ denotes the quotient map. We first record the elementary localization principle that turns integral identities into pointwise ones.

\begin{lemma}\label{lem:fundamental}
Let $g\in L^1(\Y;\Sym)$, let $V\subset\Y$ be open, and suppose that $\int_\Y B:g\dd x=0$ for every $B\in\F$ with $\supp B\subset V$. Then $g=0$ almost everywhere on $V$.
\end{lemma}

\begin{proof}
Let $E_{ij}$ denote the matrix units. For $\phi\in C^\infty(\Y)$ supported in $V$, the field $B=\phi(E_{ij}+E_{ji})$ belongs to $\F$, and $B:g=2\phi g_{ij}$ (or $2\phi g_{ii}$ if $i=j$) because $g$ is symmetric. Hence $\int_\Y\phi g_{ij}\dd x=0$ for all such $\phi$, and the fundamental lemma of the calculus of variations gives $g_{ij}=0$ almost everywhere on $V$.
\end{proof}

\begin{theorem}[First-order transversality]\label{thm:transversality}
Let $A\in\E$ and $k_0\in\Tstar\setminus\TTR$, and suppose that $\lambda_n(A,k_0)$ is a simple eigenvalue with $\nabla_k\lambda_n(A,k_0)=0$. Then the linear map
\begin{equation}\label{eq:transmap}
\F\longrightarrow\R^d,\qquad B\longmapsto\nabla_kF_B(k_0)=\frac{\partial}{\partial t}\nabla_k\lambda_n(A+tB,k_0)\Big|_{t=0}
\end{equation}
is onto. More precisely, let $\psi=a+ib$ be the Bloch wave at $(A,k_0)$; if $U\subset\R^d$ is a ball on which $\nabla a$ and $\nabla b$ are linearly independent at every point and on which $\pi$ is injective, then the restriction of \eqref{eq:transmap} to fields supported in $\pi(U)$ is already onto. Such balls exist.
\end{theorem}

Note that $\lambda_n(A,k_0)>0$ under the hypotheses, by \cref{lem:fiber}\ref{it:fiber-e}, because $0\in\TTR$. The existence of the balls $U$ is the content of the next lemma; a ball on which $\nabla a\wedge\nabla b\ne0$ contains smaller balls on which $\pi$ is injective.

\begin{lemma}[Spatial rank two]\label{lem:ranktwo}
Under the hypotheses of \cref{thm:transversality}, there is a nonempty open ball $U\subset\R^d$ such that $\nabla a(x)$ and $\nabla b(x)$ are linearly independent for every $x\in U$.
\end{lemma}

\begin{proof}
By \cref{lem:blochsolution} the gradients $\nabla a$ and $\nabla b$ are continuous, so the set where they are linearly independent is open; it therefore suffices to show that it is nonempty. Suppose, to the contrary, that $\nabla a(x)\wedge\nabla b(x)=0$ for every $x$, that is, all $2\times2$ minors $\partial_ia\,\partial_jb-\partial_ja\,\partial_ib$ vanish identically.

Since $a,b\in W^{2,p}_{\mathrm{loc}}$ for every $p<\infty$ (\cref{prop:regularity}), the current $\omega=a\nabla b-b\nabla a$ lies in $W^{1,p}_{\mathrm{loc}}$, and the product rule gives, almost everywhere,
\[
\partial_i\omega_j-\partial_j\omega_i=2\,(\partial_ia\,\partial_jb-\partial_ja\,\partial_ib)=0,
\]
because the second-order terms cancel by the symmetry of $D^2a$ and $D^2b$. Hence $\omega$ is a curl-free $\Gamma$-periodic vector field. We next show that $\omega=c+\nabla\phi$ with $c\in\R^d$ and $\phi\in\Hper$ real. Write $\omega=\sum_{m\in\Gamma^*}\hat\omega_me^{im\cdot x}$ in $L^2(\Y;\R^d)$, where $\hat\omega_m=\abs{\Y}^{-1}\int_\Y\omega e^{-im\cdot x}\dd x$. The curl-free condition becomes $m_i\hat\omega_{m,j}=m_j\hat\omega_{m,i}$ for all $i,j$ and $m$; multiplying by $m_i$ and summing over $i$, we get $\abs{m}^2\hat\omega_m=(m\cdot\hat\omega_m)m$. Therefore, setting $\hat\phi_m=(m\cdot\hat\omega_m)/(i\abs{m}^2)$ for $m\ne0$ and $\hat\phi_0=0$, we have $im\hat\phi_m=\hat\omega_m$ for $m\ne0$. Moreover $\sum_m\abs{m}^2\abs{\hat\phi_m}^2\le\sum_m\abs{\hat\omega_m}^2<\infty$, and $\hat\phi_{-m}=\overline{\hat\phi_m}$ because $\omega$ is real. Consequently $\phi=\sum_m\hat\phi_me^{im\cdot x}$ is a real function in $\Hper$ and
\begin{equation}\label{eq:hodge}
\omega=c+\nabla\phi,\qquad c=\hat\omega_0=\abs{\Y}^{-1}\int_\Y\omega\dd x .
\end{equation}

Now test the identity \eqref{eq:divfree} with $\phi$ and use \eqref{eq:groupvelocity} together with the stationarity $\nabla_k\lambda_n(A,k_0)=0$. This gives
\[
\int_\Y A\omega\cdot\omega\dd x=c\cdot\int_\Y A\omega\dd x+\int_\Y A\omega\cdot\nabla\phi\dd x=\tfrac12\,c\cdot\nabla_k\lambda_n(A,k_0)+0=0 .
\]
By ellipticity it follows that $\omega=0$ almost everywhere, and hence everywhere by continuity.

Since $\psi$ is continuous and not identically zero, there is a ball $U_0$ on which $\psi\ne0$. On the simply connected set $U_0$ we can write $\psi=\abs{\psi}e^{i\theta}$ with $\theta\in C^1(U_0)$, and then $\omega=\Im(\overline\psi\nabla\psi)=\abs{\psi}^2\nabla\theta$. Consequently $\nabla\theta=0$ on $U_0$, so $\theta\equiv\theta_0$ is constant there. It follows that the real function $f=\Im(e^{-i\theta_0}\psi)$, which is a real linear combination of $a$ and $b$ and hence a weak solution of $-\operatorname{div}(A\nabla f)=\lambda f$ on $\R^d$, vanishes on $U_0$. By \cref{thm:UCP}, $f\equiv0$, so $\tilde f=e^{-i\theta_0}\psi$ is real valued and not identically zero. Choose $x$ with $\tilde f(x)\ne0$. Then the Floquet condition $\tilde f(x+\gamma)=e^{ik_0\cdot\gamma}\tilde f(x)$ shows that $e^{ik_0\cdot\gamma}$ is real and unimodular, hence equal to $\pm1$, for every $\gamma\in\Gamma$. Therefore $e^{2ik_0\cdot\gamma}=1$ for all $\gamma\in\Gamma$, that is, $2k_0\in\Gamma^*$ and $k_0\in\TTR$. This contradicts the hypothesis $k_0\notin\TTR$.
\end{proof}

For the next lemma we fix a real-analytic family $k\mapsto u(k)$ of normalized eigenvectors near $k_0$ (\cref{lem:analytic}) and the corresponding Bloch waves $\psi(k)=e^{ik\cdot x}u(k)$.

\begin{lemma}\label{lem:firstderivwave}
Let $\lambda_0=\lambda_n(A,k_0)$ be simple with $\nabla_k\lambda_n(A,k_0)=0$, let $\eta\in\R^d$, and let $h=\partial_\eta\psi(k_0)\in H^1_{\mathrm{loc}}(\R^d)$. Then $h\in C^1(\R^d)$, $h$ is a weak solution of $-\operatorname{div}(A\nabla h)=\lambda_0h$ in $\R^d$, and
\begin{equation}\label{eq:floquetderiv}
h(x+\gamma)=e^{ik_0\cdot\gamma}\big(h(x)+i(\eta\cdot\gamma)\psi(k_0,x)\big)\qquad(x\in\R^d,\ \gamma\in\Gamma).
\end{equation}
\end{lemma}

\begin{proof}
Fix $\varphi\in C_c^\infty(\R^d)$. By \cref{lem:blochsolution}, $\int A\nabla\psi(k)\cdot\overline{\nabla\varphi}\dd x=\lambda_n(A,k)\int\psi(k)\overline\varphi\dd x$ for all $k$ near $k_0$. Both sides are real analytic in $k$, because $k\mapsto\psi(k)|_{\supp\varphi}\in H^1$ is real analytic. Differentiating in the direction $\eta$ at $k_0$ and using $\partial_\eta\lambda_n(A,k_0)=0$, we obtain $\int A\nabla h\cdot\overline{\nabla\varphi}\dd x=\lambda_0\int h\overline\varphi\dd x$. Hence $h$ is a weak solution, and $h\in C^1$ by \cref{prop:regularity}. Finally, the identity $\psi(k,x+\gamma)=e^{ik\cdot\gamma}\psi(k,x)$ holds for all $k$ as an identity in $L^2_{\mathrm{loc}}$; differentiating it in the direction $\eta$ at $k_0$ gives \eqref{eq:floquetderiv} almost everywhere, and hence everywhere by continuity.
\end{proof}

\begin{lemma}[Rank-two rigidity]\label{lem:tensorrigidity}
Under the hypotheses of \cref{thm:transversality}, let $\eta\in\R^d\setminus\{0\}$, and let $U$ be a ball on which $\nabla a$ and $\nabla b$ are linearly independent at every point. Then $\partial_\eta G_A(k_0,\cdot)$ does not vanish identically on $U$.
\end{lemma}

\begin{proof}
Let $h=\partial_\eta\psi(k_0)$ be as in \cref{lem:firstderivwave}, and write $h=h_1+ih_2$ with $h_1,h_2$ real. Differentiating \eqref{eq:G} in the direction $\eta$ at $k_0$ (see the remark after \cref{lem:HF}) gives the continuous field
\[
\partial_\eta G_A(k_0)=\Re\big(\nabla h\otimes\overline{\nabla\psi}+\nabla\psi\otimes\overline{\nabla h}\big)=ZX^T+XZ^T,
\qquad X=(\nabla a\ \ \nabla b),\quad Z=(\nabla h_1\ \ \nabla h_2),
\]
where $X$ and $Z$ are real $d\times2$ matrices with the indicated columns. Suppose, to reach a contradiction, that $ZX^T+XZ^T=0$ on $U$.

Fix $x\in U$. Since $\rank X=2$, the matrix $X^TX$ is invertible, $X:\R^2\to\R^d$ is injective, and $X^T:\R^d\to\R^2$ is onto. Let $\Pi=X(X^TX)^{-1}X^T$ be the orthogonal projection onto $\Ran X$. Applying $I-\Pi$ to the identity $ZX^T+XZ^T=0$ and using $(I-\Pi)X=0$, we get $(I-\Pi)ZX^T=0$; since $X^T$ is onto, this means $(I-\Pi)Z=0$. Hence $Z=XS$ with $S=(X^TX)^{-1}X^TZ$, a real $2\times2$ matrix depending continuously on $x$. Substituting into the identity gives $X(S+S^T)X^T=0$, and multiplying on the left by $(X^TX)^{-1}X^T$ and on the right by $X(X^TX)^{-1}$ yields $S+S^T=0$. Therefore $S=\begin{psmallmatrix}0&s\\-s&0\end{psmallmatrix}$ for a real number $s=s(x)$, and reading off the columns of $Z=XS$ gives $\nabla h_1=-s\nabla b$ and $\nabla h_2=s\nabla a$. In other words, there is a real continuous function $s$ on $U$ with
\begin{equation}\label{eq:rotgrad}
\nabla h=is\,\nabla\psi\qquad\text{on }U .
\end{equation}

We claim that $s$ is constant on $U$. Fix $x_0\in U$. After relabelling the coordinates, the matrix $\big(\partial_ja(x_0),\partial_jb(x_0)\big)_{j=1,2}$ is invertible, and hence the $C^1$ map $\Phi(x)=(a(x),b(x),x_3,\dots,x_d)$ has an invertible derivative at $x_0$. By the inverse function theorem, $\Phi$ is a $C^1$ diffeomorphism from an open neighbourhood $W\subset U$ of $x_0$ onto an open cube $Q$. Put $\tilde h=h\circ\Phi^{-1}$ and $\tilde s=s\circ\Phi^{-1}$. By the chain rule, $\nabla_xh=D\Phi^T\nabla_y\tilde h$, $\nabla_xa=D\Phi^Te_1$ and $\nabla_xb=D\Phi^Te_2$; since $D\Phi^T$ is invertible, \eqref{eq:rotgrad} becomes $\nabla_y\tilde h=i\tilde s\,(e_1+ie_2)$, that is,
\[
\partial_{y_1}\tilde h=i\tilde s,\qquad\partial_{y_2}\tilde h=-\tilde s,\qquad\partial_{y_j}\tilde h=0\quad(j\ge3).
\]
Because distributional derivatives commute, $\partial_{y_2}\partial_{y_1}\tilde h=\partial_{y_1}\partial_{y_2}\tilde h$ gives $i\,\partial_{y_2}\tilde s=-\partial_{y_1}\tilde s$ in $\mathcal D'(Q)$. Since $\tilde s$ is real, both sides of this identity are real distributions multiplied by $i$ and by $-1$ respectively, so taking real and imaginary parts gives $\partial_{y_1}\tilde s=\partial_{y_2}\tilde s=0$. Similarly, for $j\ge3$, $i\,\partial_{y_j}\tilde s=\partial_{y_j}\partial_{y_1}\tilde h=\partial_{y_1}\partial_{y_j}\tilde h=0$. Hence $\nabla\tilde s=0$ in $\mathcal D'(Q)$, and since $Q$ is connected, $\tilde s$ is constant on $Q$. Thus $s$ is locally constant on the connected set $U$, and therefore $s\equiv s_0$ on $U$.

Consequently, by \eqref{eq:rotgrad}, the function $f=h-is_0\psi$ has zero gradient on $U$, so $f\equiv C_0$ on $U$ for some constant $C_0$. By \cref{lem:blochsolution,lem:firstderivwave}, $f$ is a weak solution of $-\operatorname{div}(A\nabla f)=\lambda_0f$ on $\R^d$; testing this equation with $\varphi\in C_c^\infty(U)$ gives $0=\lambda_0C_0\int\varphi\dd x$, and since $\lambda_0>0$ we conclude $C_0=0$. By \cref{thm:UCP}, $f\equiv0$ on $\R^d$, that is, $h=is_0\psi$. Inserting this into \eqref{eq:floquetderiv} and using $\psi(x+\gamma)=e^{ik_0\cdot\gamma}\psi(x)$, we obtain $(\eta\cdot\gamma)\psi(x)=0$ for all $x$ and $\gamma$. Since $\psi\not\equiv0$, it follows that $\eta\cdot\gamma=0$ for every $\gamma\in\Gamma$, and since $\Gamma$ spans $\R^d$, $\eta=0$. This contradicts the assumption $\eta\ne0$.
\end{proof}

\begin{proof}[Proof of \cref{thm:transversality}]
Suppose that the range of \eqref{eq:transmap}, restricted to fields supported in $\pi(U)$ for a ball $U$ as in the statement, is a proper subspace of $\R^d$. Then there is $\eta\ne0$ orthogonal to it, and by \eqref{eq:HFderiv} we have $\int_\Y B:\partial_\eta G_A(k_0)\dd x=\eta\cdot\nabla_kF_B(k_0)=0$ for every $B\in\F$ supported in $\pi(U)$. By \cref{lem:fundamental}, $\partial_\eta G_A(k_0)=0$ almost everywhere on $\pi(U)$; since $\pi$ is injective on $U$ and $\partial_\eta G_A(k_0)$ is continuous and periodic, it vanishes identically on $U$. This contradicts \cref{lem:tensorrigidity}. Hence the restricted map is onto, and a fortiori so is \eqref{eq:transmap}. Finally, \cref{lem:ranktwo} provides a ball on which $\nabla a\wedge\nabla b\ne0$, and every sufficiently small ball inside it has the required properties.
\end{proof}

\begin{remark}\label{rem:fullmatrix}
The proof uses all of $\F$: the vanishing of $\int_\Y B:\partial_\eta G_A(k_0)\dd x$ for all symmetric matrix fields $B$ is what yields the pointwise matrix identity $ZX^T+XZ^T=0$. For scalar perturbations $B=\sigma I$ one only learns that $\tr\partial_\eta G_A(k_0)=2\nabla h_1\cdot\nabla a+2\nabla h_2\cdot\nabla b$ vanishes, which does not lead to \eqref{eq:rotgrad}.
\end{remark}

\section{Second-order positivity at time-reversal points}\label{sec:TR}

\subsection{The real gauge}

Throughout this section we fix a representative $k_0\in\R^d$ of a point of $\TTR$, so that $2k_0\in\Gamma^*$, and we use the same letter for its class in $\Tstar$. Since $2k_0\in\Gamma^*$, the function $e_0(x)=e^{2ik_0\cdot x}$ is $\Gamma$-periodic, and every Floquet multiplier $e^{ik_0\cdot\gamma}$, $\gamma\in\Gamma$, equals $\pm1$.

\begin{lemma}[Real gauge]\label{lem:realgauge}
Let $A\in\E$ and suppose that $\lambda_0=\lambda_n(A,k_0)$ is simple.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:rg-a} $\lambda_n(A,k_0+\kappa)=\lambda_n(A,k_0-\kappa)$ for every $\kappa\in\R^d$; consequently $\nabla_k\lambda_n(A,k_0)=0$.
\item\label{it:rg-b} There is a real-analytic family $\kappa\mapsto u(\kappa)\in\Hper$, defined for $\kappa$ near $0$, of normalized eigenvectors of $L_A(k_0+\kappa)$ for $\lambda_n(A,k_0+\kappa)$, whose Bloch waves $\psi(\kappa)=e^{i(k_0+\kappa)\cdot x}u(\kappa)$ satisfy
\begin{equation}\label{eq:realgauge}
\psi(-\kappa)=\overline{\psi(\kappa)} .
\end{equation}
\item\label{it:rg-c} Consequently $u_*:=\psi(0)$ is real valued; for every $\eta\in\R^d$ there are real-valued functions $h_\eta$ and $z_\eta$ with
\begin{equation}\label{eq:hz}
\partial_\eta\psi(0)=ih_\eta,\qquad\partial_\eta^2\psi(0)=z_\eta ;
\end{equation}
and $G_A(k_0+\kappa)=G_A(k_0-\kappa)$, so that $\partial_\eta G_A(k_0)=0$ for every $\eta$.
\end{enumerate}
\end{lemma}

\begin{proof}
Define the antiunitary involution $J$ of $L^2(\Y)$ by $Jv=\overline{e_0}\,\overline v=e^{-2ik_0\cdot x}\overline v$; it maps $\Hper$ onto itself and satisfies $\ip{Jv}{Jw}=\ip{w}{v}$. A direct computation gives
\[
D_{k_0-\kappa}(Jv)=e^{-2ik_0\cdot x}\big(\nabla\overline v-2ik_0\overline v+i(k_0-\kappa)\overline v\big)=e^{-2ik_0\cdot x}\,\overline{D_{k_0+\kappa}v},
\]
and therefore, since $A$ is real,
\begin{equation}\label{eq:Jform}
a_{A,k_0-\kappa}(Jv,Jw)=\int_\Y A\,\overline{D_{k_0+\kappa}v}\cdot D_{k_0+\kappa}w\dd x=\overline{a_{A,k_0+\kappa}(v,w)}=a_{A,k_0+\kappa}(w,v).
\end{equation}
Let $v$ be in the domain of $L_A(k_0+\kappa)$. Then, for every $w\in\Hper$, \eqref{eq:Jform} gives $a_{A,k_0-\kappa}(Jv,Jw)=\ip{w}{L_A(k_0+\kappa)v}=\ip{JL_A(k_0+\kappa)v}{Jw}$. Since $Jw$ ranges over $\Hper$, the first representation theorem \cite[Theorem~VI.2.1]{Kat95} shows that $Jv$ lies in the domain of $L_A(k_0-\kappa)$ and $L_A(k_0-\kappa)Jv=JL_A(k_0+\kappa)v$. By symmetry of the roles of $\pm\kappa$, $JL_A(k_0+\kappa)J^{-1}=L_A(k_0-\kappa)$.

\ref{it:rg-a} Since $J$ is antiunitary and the eigenvalues are real, $J$ maps each eigenspace of $L_A(k_0+\kappa)$ bijectively onto the eigenspace of $L_A(k_0-\kappa)$ for the same eigenvalue. Hence the two operators have the same eigenvalues with the same multiplicities, which proves the identity. As $\lambda_n(A,\cdot)$ is differentiable at $k_0$ by \cref{lem:analytic}, an even function of $\kappa$ has vanishing gradient at $\kappa=0$.

\ref{it:rg-b} Let $P(\kappa)$ be the orthogonal projection onto the eigenspace of $L_A(k_0+\kappa)$ for $\lambda_n(A,k_0+\kappa)$, which is one-dimensional for small $\kappa$ by \cref{lem:analytic}\ref{it:an-a}. By the proof of \ref{it:rg-a}, $J$ maps the range of $P(\kappa)$ onto the range of $P(-\kappa)$, so $JP(\kappa)J^{-1}=P(-\kappa)$. At $\kappa=0$, $J$ preserves the one-dimensional range of $P(0)$; hence, for a normalized $u_0$ in this range, $Ju_0=e^{i\theta}u_0$ for some $\theta\in\R$, and replacing $u_0$ by $e^{i\theta/2}u_0$ we achieve $Ju_0=u_0$. Put $w(\kappa)=P(\kappa)u_0$ and $u(\kappa)=w(\kappa)/\norm{w(\kappa)}$; by the proof of \cref{lem:analytic}\ref{it:an-b} this is a real-analytic family of normalized eigenvectors. Moreover $Jw(\kappa)=P(-\kappa)Ju_0=w(-\kappa)$ and $\norm{w(-\kappa)}=\norm{w(\kappa)}$, so $Ju(\kappa)=u(-\kappa)$. Consequently
\[
\psi(-\kappa)=e^{i(k_0-\kappa)\cdot x}e^{-2ik_0\cdot x}\,\overline{u(\kappa)}=e^{-i(k_0+\kappa)\cdot x}\,\overline{u(\kappa)}=\overline{\psi(\kappa)} .
\]

\ref{it:rg-c} Setting $\kappa=0$ in \eqref{eq:realgauge} shows that $u_*$ is real. Next, put $\kappa=t\eta$ with $t\in\R$ and differentiate \eqref{eq:realgauge}, an identity between real-analytic $H^1_{\mathrm{loc}}$-valued functions of $t$, once and twice at $t=0$. This gives $-\partial_\eta\psi(0)=\overline{\partial_\eta\psi(0)}$ and $\partial_\eta^2\psi(0)=\overline{\partial_\eta^2\psi(0)}$, which is \eqref{eq:hz}. Finally, by \eqref{eq:realgauge}, $G_A(k_0-\kappa)=\Re(\overline{\nabla\psi(\kappa)}\otimes\nabla\psi(\kappa))$, which is the transpose of $G_A(k_0+\kappa)$ and hence equal to it, because $G_A$ is symmetric. Therefore $\kappa\mapsto G_A(k_0+\kappa)$ is even, and its first derivatives vanish at $\kappa=0$.
\end{proof}

\begin{lemma}[Differentiated equations]\label{lem:diffeq}
In the situation of \cref{lem:realgauge}, let $\eta\in\R^d$. Then $u_*$, $h_\eta$ and $z_\eta$ belong to $C^1(\R^d)$ and are weak solutions on $\R^d$ of
\begin{equation}\label{eq:diffeq}
-\operatorname{div}(A\nabla u_*)=\lambda_0u_*,\qquad-\operatorname{div}(A\nabla h_\eta)=\lambda_0h_\eta,\qquad-\operatorname{div}(A\nabla z_\eta)=\lambda_0z_\eta+\big(\partial_\eta^2\lambda_n(A,k_0)\big)u_* .
\end{equation}
Moreover, for all $x\in\R^d$ and $\gamma\in\Gamma$,
\begin{equation}\label{eq:floquetTR}
h_\eta(x+\gamma)=e^{ik_0\cdot\gamma}\big(h_\eta(x)+(\eta\cdot\gamma)u_*(x)\big),
\end{equation}
and the second derivative $\Theta_\eta:=\partial_\eta^2G_A(k_0)$ is the continuous field
\begin{equation}\label{eq:Theta}
\Theta_\eta=2\,\nabla h_\eta\otimes\nabla h_\eta+\nabla u_*\otimes\nabla z_\eta+\nabla z_\eta\otimes\nabla u_* .
\end{equation}
\end{lemma}

\begin{proof}
Fix $\varphi\in C_c^\infty(\R^d)$ and write $\lambda(t)=\lambda_n(A,k_0+t\eta)$. By \cref{lem:blochsolution}, $\int A\nabla\psi(t\eta)\cdot\overline{\nabla\varphi}\dd x=\lambda(t)\int\psi(t\eta)\overline\varphi\dd x$ for small $t$, and both sides are real analytic in $t$. Differentiating once at $t=0$ and using \eqref{eq:hz} and $\lambda'(0)=0$ (\cref{lem:realgauge}\ref{it:rg-a}), we obtain $i\int A\nabla h_\eta\cdot\overline{\nabla\varphi}\dd x=i\lambda_0\int h_\eta\overline\varphi\dd x$. Differentiating twice at $t=0$, we obtain $\int A\nabla z_\eta\cdot\overline{\nabla\varphi}\dd x=\lambda''(0)\int u_*\overline\varphi\dd x+2\lambda'(0)\int ih_\eta\overline\varphi\dd x+\lambda_0\int z_\eta\overline\varphi\dd x$, in which the middle term vanishes. Together with \cref{lem:blochsolution} for $u_*$, this proves \eqref{eq:diffeq}. We now establish the regularity in order. First, $u_*\in C^1(\R^d)$ by \cref{lem:blochsolution}. Next, $h_\eta$ solves a homogeneous equation, so $h_\eta\in C^1(\R^d)$ by \cref{prop:regularity} with $g=0$. Finally, $z_\eta$ solves $\operatorname{div}(A\nabla z_\eta)+\lambda_0z_\eta=g$ with $g=-\big(\partial_\eta^2\lambda_n(A,k_0)\big)u_*$, which is locally bounded because $u_*$ is continuous; hence $z_\eta\in C^1(\R^d)$ by \cref{prop:regularity}.

Next, differentiating the identity $\psi(t\eta,x+\gamma)=e^{i(k_0+t\eta)\cdot\gamma}\psi(t\eta,x)$ at $t=0$ gives $ih_\eta(x+\gamma)=e^{ik_0\cdot\gamma}\big(i(\eta\cdot\gamma)u_*(x)+ih_\eta(x)\big)$, which is \eqref{eq:floquetTR}.

Finally, put $p=\nabla u_*$, $P=\nabla h_\eta$ and $Q=\nabla z_\eta$. By real analyticity, $\nabla\psi(t\eta)=p+itP+\tfrac{t^2}2Q+O(t^3)$ in $L^2_{\mathrm{loc}}$. Multiplying this expansion by its complex conjugate and taking real parts, we find, in $L^1_{\mathrm{loc}}$,
\[
G_A(k_0+t\eta)=p\otimes p+t^2\Big(P\otimes P+\tfrac12\,p\otimes Q+\tfrac12\,Q\otimes p\Big)+O(t^3),
\]
because the term linear in $t$, namely $it(P\otimes p-p\otimes P)$, is purely imaginary. Since the coefficient of $t^2$ in the Taylor expansion of $G_A(k_0+t\eta)$ is $\frac12\partial_\eta^2G_A(k_0)$, this yields \eqref{eq:Theta}.
\end{proof}

\subsection{Rigidity of parallel gradients}

We begin with an elementary statement about harmonic functions.

\begin{lemma}\label{lem:harmonic}
Let $H\in\Sym$ satisfy $H\ge0$ and $\tr H>0$. Let $P$ be harmonic in $B_2\subset\R^d$ with $P(0)=0$ and $\nabla P(0)=0$, and suppose that $\nabla P(y)\wedge Hy=0$ for every $y\in B_{3/2}$. Then $P\equiv0$ in $B_2$.
\end{lemma}

\begin{proof}
Since $\tr H>0$, the rank $r$ of $H$ is at least one. Choose an orthonormal eigenbasis $e_1,\dots,e_d$ with $He_j=\kappa_je_j$, where $\kappa_1\ge\dots\ge\kappa_r>0=\kappa_{r+1}=\dots=\kappa_d$, and put $q(y)=y\cdot Hy$. Since a harmonic function is real analytic and $B_2$ is connected, it suffices to show that $P$ vanishes on a nonempty open subset of $B_2$.

\emph{Case $r=1$.} Then $Hy=\kappa_1y_1e_1$, where $y_j=y\cdot e_j$. For $y\in B_{3/2}$ with $y_1\ne0$, the hypothesis says that $\nabla P(y)$ is parallel to $e_1$, so $\partial_{y_j}P(y)=0$ for $j\ge2$. By continuity, $\partial_{y_j}P=0$ on all of $B_{3/2}$ for $j\ge2$. Hence $P(y)=g(y_1)$ on the convex set $B_{3/2}$ for a smooth function $g$ of one variable. Then $0=\Delta P=g''(y_1)$, so $g$ is affine; moreover $g'(0)=\partial_{y_1}P(0)=0$ and $g(0)=P(0)=0$. Therefore $P\equiv0$ on $B_{3/2}$.

\emph{Case $r\ge2$.} Choose $s_0\in(0,\kappa_r/4)$. Then every $y'\in\Ran H$ with $q(y')\le s_0$ satisfies $\abs{y'}^2\le q(y')/\kappa_r<1/4$. For $0<s<s_0$ let $S_s=\{y\in B_{3/2}:q(y)=s\}$, and decompose $y=y'+y''$ with $y'\in\Ran H$ and $y''\in\Ker H$, so that $q(y)=q(y')$. Thus $S_s$ consists of the points $y'+y''$ with $y'$ in the ellipsoid $E_s=\{y'\in\Ran H:q(y')=s\}$ and $\abs{y''}^2<9/4-\abs{y'}^2$. The ellipsoid $E_s$ is homeomorphic to the sphere of dimension $r-1\ge1$, hence path connected, and over each of its points the set of admissible $y''$ is a nonempty ball containing $0$. Consequently $S_s$ is path connected. Moreover $S_s$ is a smooth hypersurface, because $\nabla q(y)=2Hy\ne0$ when $q(y)>0$. Let $\sigma$ be a $C^1$ path in $S_s$. Since $q\circ\sigma$ is constant, $H\sigma\cdot\sigma'=0$; since $H\sigma\ne0$ and $\nabla P(\sigma)\wedge H\sigma=0$, $\nabla P(\sigma)$ is a multiple of $H\sigma$; therefore $(P\circ\sigma)'=\nabla P(\sigma)\cdot\sigma'=0$. As any two points of the connected manifold $S_s$ are joined by a piecewise $C^1$ path in $S_s$, it follows that $P$ is constant on $S_s$.

Define $f(s)=P(\sqrt{s/\kappa_1}\,e_1)$ for $0<s<s_0$; the point $\sqrt{s/\kappa_1}\,e_1$ lies in $S_s$. By the previous paragraph,
\[
P(y)=f(q(y))\qquad\text{for }y\in U_+:=\{y\in B_{3/2}:0<q(y)<s_0\}.
\]
Moreover $f\in C^\infty((0,s_0))$ and $f(s)\to P(0)=0$ as $s\downarrow0$. Since $U_+$ is open and $P$ is harmonic, the chain rule gives
\begin{equation}\label{eq:radialode}
0=\Delta P(y)=4f''(q(y))\abs{Hy}^2+2f'(q(y))\tr H\qquad(y\in U_+).
\end{equation}
Suppose first that $\kappa_1>\kappa_r$. For $s\in(0,s_0)$ the points $y_1=\sqrt{s/\kappa_1}\,e_1$ and $y_r=\sqrt{s/\kappa_r}\,e_r$ lie in $U_+$, satisfy $q(y_1)=q(y_r)=s$, and have $\abs{Hy_1}^2=\kappa_1s$ and $\abs{Hy_r}^2=\kappa_rs$. Subtracting the two instances of \eqref{eq:radialode} gives $4f''(s)s(\kappa_1-\kappa_r)=0$, hence $f''(s)=0$, and then \eqref{eq:radialode} gives $f'(s)\tr H=0$, hence $f'(s)=0$. Thus $f$ is constant on $(0,s_0)$, and since $f(s)\to0$, $f\equiv0$. Suppose next that $\kappa_1=\dots=\kappa_r=:\kappa$. Then $\abs{Hy}^2=\kappa q(y)$ and $\tr H=r\kappa$, so \eqref{eq:radialode} becomes $sf''(s)+\frac r2f'(s)=0$, that is, $(s^{r/2}f'(s))'=0$. Hence $f'(s)=Cs^{-r/2}$ for a constant $C$, and for $0<\sigma<s<s_0$
\[
f(s)-f(\sigma)=C\int_\sigma^s\tau^{-r/2}\dd\tau .
\]
As $\sigma\downarrow0$ the left-hand side tends to $f(s)$, whereas the integral diverges because $r\ge2$; therefore $C=0$, $f$ is constant, and again $f\equiv0$. In both cases $P=0$ on the nonempty open set $U_+$, which completes the proof.
\end{proof}

\begin{proposition}[Parallel-gradient rigidity]\label{prop:rigidity}
Let $\Omega\subset\R^d$ be open and connected, let $A\in W^{1,\infty}_{\mathrm{loc}}(\Omega;\Sym)$ be uniformly positive definite on compact subsets of $\Omega$, let $\lambda>0$, and let $u,h\in H^1_{\mathrm{loc}}(\Omega)$ be real weak solutions of $-\operatorname{div}(A\nabla f)=\lambda f$. Suppose that $u$ has a local maximum at $x_*\in\Omega$ with $u(x_*)>0$, and that
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:rig-a} $\nabla h(x)\wedge\nabla u(x)=0$ for every $x\in\Omega$, and
\item\label{it:rig-b} $\nabla h(x_*)=0$.
\end{enumerate}
Then $h=Cu$ on $\Omega$, where $C=h(x_*)/u(x_*)$.
\end{proposition}

\begin{proof}
By \cref{prop:regularity}, $u,h\in C^1(\Omega)$. Put $m=u(x_*)>0$ and $v=h-(h(x_*)/m)u$. Then $v$ is a weak solution of the same equation, $v(x_*)=0$, and $\nabla v(x_*)=0$ by \ref{it:rig-b} and because $\nabla u(x_*)=0$ at the interior maximum. Moreover $\nabla v\wedge\nabla u=\nabla h\wedge\nabla u=0$ on $\Omega$ by \ref{it:rig-a}. We must show that $v\equiv0$; suppose, to the contrary, that $v\not\equiv0$.

\emph{Normalization.} Let $M=A(x_*)^{1/2}$, choose $\rho_0>0$ with $x_*+M\overline{B_{\rho_0}}\subset\Omega$, and put $\tilde u(y)=u(x_*+My)$, $\tilde v(y)=v(x_*+My)$ and $\tilde A(y)=M^{-1}A(x_*+My)M^{-1}$ for $y\in B_{\rho_0}$. Since $\nabla_y\tilde f(y)=M\nabla_xf(x_*+My)$, the change of variables $x=x_*+My$ in the weak formulation shows that $\tilde u$ and $\tilde v$ are weak solutions of $-\operatorname{div}(\tilde A\nabla f)=\lambda f$ in $B_{\rho_0}$. Moreover $\tilde A$ is Lipschitz and uniformly positive definite, and $\tilde A(0)=I$. Since $M$ is invertible, $\nabla\tilde v\wedge\nabla\tilde u=0$ in $B_{\rho_0}$. Furthermore, $\tilde u$ has a local maximum at $0$ with $\tilde u(0)=m$, and $\tilde v(0)=0$, $\nabla\tilde v(0)=0$. Finally, $\tilde v\not\equiv0$ on $B_{\rho_0}$, since otherwise $v$ would vanish on a nonempty open set and hence on $\Omega$ by \cref{thm:UCP}.

\emph{Step 1: the expansion of $\tilde u$.} By \cref{thm:CDK} there is a symmetric matrix $H$ such that
\begin{equation}\label{eq:uexp}
\sup_{\abs{y}\le r}\abs{\nabla\tilde u(y)+Hy}=o(r)\qquad(r\downarrow0).
\end{equation}
For fixed $y$ and small $r>0$, integration along the segment from $0$ to $ry$ and \eqref{eq:uexp} give
\[
\tilde u(ry)-\tilde u(0)=\int_0^1\nabla\tilde u(\tau ry)\cdot ry\dd\tau=-\tfrac{r^2}{2}\,Hy\cdot y+o(r^2).
\]
Since $0$ is a local maximum, the left-hand side is nonpositive for small $r$, hence $Hy\cdot y\ge0$; thus $H\ge0$. We next show that $\tr H=\lambda m$. Choose $\varphi\in C_c^\infty(B_1)$ with $\int\varphi=1$, and for $0<r<\rho_0$ test the equation of $\tilde u$ with $\varphi(\cdot/r)$. After the substitution $y=rz$ and division by $r^d$, this gives
\[
\int_{B_1}\tilde A(rz)\,\frac{\nabla\tilde u(rz)}{r}\cdot\nabla\varphi(z)\dd z=\lambda\int_{B_1}\tilde u(rz)\varphi(z)\dd z .
\]
As $r\downarrow0$, $\tilde A(rz)\to I$ uniformly on $B_1$ because $\tilde A$ is Lipschitz with $\tilde A(0)=I$; moreover $\nabla\tilde u(rz)/r\to-Hz$ uniformly on $B_1$ by \eqref{eq:uexp}, and $\tilde u(rz)\to m$ uniformly by continuity. Hence, passing to the limit and integrating by parts against the smooth vector field $z\mapsto Hz$, whose divergence is $\tr H$,
\[
\lambda m=-\int_{B_1}Hz\cdot\nabla\varphi(z)\dd z=\int_{B_1}\operatorname{div}(Hz)\,\varphi(z)\dd z=\tr H .
\]
Consequently $H\ge0$ and $\tr H=\lambda m>0$.

\emph{Step 2: a blow-up of $\tilde v$.} By \cref{prop:blowup} in \cref{app:blowup}, applied to $\tilde v$ and $\tilde A$, there are radii $\rho_j\downarrow0$, constants $c_j>0$, and a harmonic function $P$ in $B_2$ with
\[
\int_{B_1}P^2\dd y=1,\qquad P(0)=0,\qquad\nabla P(0)=0,
\]
such that $V_j(y)=\tilde v(\rho_jy)/c_j$ converges to $P$ in $C^1(\overline{B_{3/2}})$.

\emph{Step 3: the limit of the parallel-gradient relation.} Fix $y\in B_{3/2}$ and let $j$ be so large that $\frac32\rho_j<\rho_0$. Then $\nabla\tilde v(\rho_jy)\wedge\nabla\tilde u(\rho_jy)=0$. Here $\nabla V_j(y)=(\rho_j/c_j)\nabla\tilde v(\rho_jy)$ and, by \eqref{eq:uexp}, $\nabla\tilde u(\rho_jy)=\rho_j(-Hy+\eps_j(y))$ with $\sup_{B_{3/2}}\abs{\eps_j}\to0$. Since the wedge product is bilinear, multiplying the first factor by $\rho_j/c_j$ and dividing the second by $\rho_j$ gives $\nabla V_j(y)\wedge(-Hy+\eps_j(y))=0$. Letting $j\to\infty$, we obtain $\nabla P(y)\wedge Hy=0$ for every $y\in B_{3/2}$.

\emph{Step 4: conclusion.} By Steps 1--3, $P$ satisfies all hypotheses of \cref{lem:harmonic}, and therefore $P\equiv0$. This contradicts $\int_{B_1}P^2\dd y=1$. Hence $v\equiv0$, that is, $h=(h(x_*)/m)\,u$ on $\Omega$.
\end{proof}

\begin{remark}\label{rem:rigidity}
Hypothesis \ref{it:rig-b} cannot be dropped. For $d=1$, $A=1$ and $\lambda=1$, the solutions $u=\cos x$ and $h=\sin x$ have parallel gradients everywhere, $u$ has a positive maximum at $0$, and yet $h$ is not a multiple of $u$; correspondingly, the blow-up of $h$ at $0$ is the linear harmonic function $y$, which escapes \cref{lem:harmonic} only because $\nabla P(0)\ne0$. We also note that the frequency-function method \cite{GL86,Lin91} shows that blow-up limits as in Step~2 are homogeneous harmonic polynomials; we do not need this, because \cref{lem:harmonic} uses only harmonicity near the origin.
\end{remark}

\subsection{A nonvanishing tensor on the positive cone}

For $M\in\Sym$ define the continuous, $\Gamma$-periodic, symmetric matrix field
\begin{equation}\label{eq:ThetaM}
\Theta_M=\sum_{i,j=1}^dM_{ij}\,\partial_{k_i}\partial_{k_j}G_A(k_0).
\end{equation}
If $M=\sum_j\mu_j\eta_j\otimes\eta_j$, then $\Theta_M=\sum_j\mu_j\Theta_{\eta_j}$, because $\partial_\eta^2=\sum_{i,l}\eta_i\eta_l\partial_{k_i}\partial_{k_l}$.

\begin{proposition}\label{prop:cone}
Let $A\in\E$, let $k_0\in\TTR$, and suppose that $\lambda_0=\lambda_n(A,k_0)$ is simple and positive. Then $\Theta_M\not\equiv0$ for every $M\in\Sym$ with $M\ge0$ and $M\ne0$.
\end{proposition}

\begin{proof}
Suppose, to the contrary, that $\Theta_M\equiv0$ for some $M\ge0$, $M\ne0$. By the spectral theorem, $M=\sum_{j=1}^s\mu_j\eta_j\otimes\eta_j$ with $s\ge1$, $\mu_j>0$ and orthonormal $\eta_j$. Write $p=\nabla u_*$, $P_j=\nabla h_{\eta_j}$ and $Q_j=\nabla z_{\eta_j}$. Then \eqref{eq:Theta} gives, at every point of $\R^d$,
\begin{equation}\label{eq:sumzero}
0=\sum_{j=1}^s\mu_j\big(2P_j\otimes P_j+p\otimes Q_j+Q_j\otimes p\big).
\end{equation}
At a point where $p\ne0$, let $\Pi=I-p\otimes p/\abs{p}^2$ be the orthogonal projection onto $p^\perp$. Since $\Pi p=0$, conjugating \eqref{eq:sumzero} by $\Pi$ gives $\sum_j2\mu_j(\Pi P_j)\otimes(\Pi P_j)=0$; taking the trace yields $\sum_j2\mu_j\abs{\Pi P_j}^2=0$, hence $\Pi P_j=0$, that is, $P_j$ is parallel to $p$. At a point where $p=0$, \eqref{eq:sumzero} reduces to $\sum_j2\mu_jP_j\otimes P_j=0$, and taking the trace gives $P_j=0$. Consequently, for every $j$,
\begin{equation}\label{eq:parallelhj}
\nabla h_{\eta_j}\wedge\nabla u_*=0\ \text{ on }\R^d,\qquad\nabla h_{\eta_j}=0\ \text{ wherever }\nabla u_*=0 .
\end{equation}

Next we show that $u_*$ attains a positive maximum. The function $u_*$ is real, continuous and not identically zero, and $u_*(x+\gamma)=\pm u_*(x)$ for all $\gamma$. If $e^{ik_0\cdot\gamma}=-1$ for some $\gamma$, then $u_*(x+\gamma)=-u_*(x)$, so $u_*$ takes both signs. Otherwise all multipliers equal $1$, so $u_*$ is $\Gamma$-periodic and, by \cref{lem:blochsolution} and the unfolding argument used there, $\int_\Y A\nabla u_*\cdot\nabla\phi\dd x=\lambda_0\int_\Y u_*\phi\dd x$ for every $\phi\in\Hper$; taking $\phi=1$ gives $\int_\Y u_*\dd x=0$ because $\lambda_0>0$, so again $u_*$ takes both signs. In either case $\sup u_*>0$. Moreover, the set of values of $u_*$ on $\R^d$ is contained in the set of values of $\pm u_*$ on the closure of a fundamental cell, which is compact; hence $\sup u_*$ is attained at some $x_*\in\R^d$, and $u_*(x_*)>0$.

By \eqref{eq:diffeq} and \eqref{eq:parallelhj}, the pair $u=u_*$, $h=h_{\eta_j}$ satisfies all hypotheses of \cref{prop:rigidity} with $\Omega=\R^d$ and $\lambda=\lambda_0>0$; in particular $\nabla h_{\eta_j}(x_*)=0$ because $\nabla u_*(x_*)=0$. Therefore $h_{\eta_j}=C_ju_*$ for a constant $C_j$. Inserting this into \eqref{eq:floquetTR} and using $u_*(x+\gamma)=e^{ik_0\cdot\gamma}u_*(x)$, we obtain $(\eta_j\cdot\gamma)u_*(x)=0$ for all $x$ and $\gamma$. Since $u_*\not\equiv0$ and $\Gamma$ spans $\R^d$, it follows that $\eta_j=0$, which contradicts the orthonormality of the $\eta_j$.
\end{proof}

\subsection{A coefficient direction that increases the Hessian}

\begin{theorem}\label{thm:positiveHessian}
Let $A\in\E$, let $k_0\in\TTR$, and suppose that $\lambda_n(A,k_0)$ is simple and positive. Then there is $B\in\F$ such that
\begin{equation}\label{eq:RB}
R(B):=\frac{\partial}{\partial t}D_k^2\lambda_n(A+tB,k_0)\Big|_{t=0}
\end{equation}
is positive definite. Consequently $R(-B)=-R(B)$ is negative definite.
\end{theorem}

\begin{proof}
By \eqref{eq:HFderiv}, $R(B)_{ij}=\int_\Y B:\partial_{k_i}\partial_{k_j}G_A(k_0)\dd x$, so $R:\F\to\Sym$ is linear. Let $\mathcal L=R(\F)$, a linear subspace of $\Sym$. Suppose that $\mathcal L$ contains no positive definite matrix. Then \cref{lem:cone} in \cref{app:cone} provides $M\in\Sym$ with $M\ge0$, $M\ne0$ and $M:X=0$ for all $X\in\mathcal L$. Hence, for every $B\in\F$,
\[
0=M:R(B)=\sum_{i,j}M_{ij}\int_\Y B:\partial_{k_i}\partial_{k_j}G_A(k_0)\dd x=\int_\Y B:\Theta_M\dd x .
\]
By \cref{lem:fundamental}, $\Theta_M=0$ almost everywhere, and hence everywhere by continuity. This contradicts \cref{prop:cone}. Therefore $\mathcal L$ contains a positive definite matrix $R(B)$ with $B\in\F$.
\end{proof}

\begin{corollary}\label{cor:TRnondeg}
Let $A\in\E$, let $k_0\in\TTR$, and suppose that $\lambda_n(A,k_0)$ is simple and positive. Let $B_0$ be as in \cref{thm:positiveHessian}, and let $H_0=D^2_k\lambda_n(A,k_0)$. Then there is $t_0>0$ such that for every $t\in(0,t_0)$ the following hold: $A+tB_0\in\E$; $\lambda_n(A+tB_0,k_0)$ is simple; and $D_k^2\lambda_n(A+tB_0,k_0)$ is nonsingular. If $H_0\ge0$, then $D_k^2\lambda_n(A+tB_0,k_0)>0$ for $t\in(0,t_0)$; if $H_0\le0$, then $D_k^2\lambda_n(A-tB_0,k_0)<0$ for $t\in(0,t_0)$.
\end{corollary}

\begin{proof}
Since $\E$ is open, $A+tB_0\in\E$ for small $\abs t$, and simplicity persists by \cref{lem:analytic}\ref{it:an-a}. By \cref{lem:analytic}\ref{it:an-b}, $H(t)=D_k^2\lambda_n(A+tB_0,k_0)$ is real analytic in $t$, so $H(t)=H_0+tR+E(t)$ with $R=R(B_0)>0$ and $\norm{E(t)}\le C_3t^2$ for $\abs t\le t_1$. Let $\rho>0$ be the smallest eigenvalue of $R$. Let $K=\Ker H_0$ and write matrices in block form with respect to $\R^d=K\oplus K^\perp$; then $H_0=\operatorname{diag}(0,H_\perp)$ with $H_\perp$ invertible on $K^\perp$. Two degenerate cases are treated directly by the Taylor expansion. If $K=\{0\}$, then $H_0$ is invertible, so $H(t)$ is invertible for small $t$ by continuity, and $H(t)>0$ if $H_0>0$. If $K=\R^d$, that is $H_0=0$, then $H(t)=tR+E(t)\ge(t\rho-C_3t^2)I>0$ for $0<t<\rho/C_3$. So assume $\{0\}\ne K\ne\R^d$. Write
\[
H(t)=\begin{pmatrix}tR_{11}+E_{11}(t)&X(t)\\X(t)^T&D(t)\end{pmatrix},\qquad X(t)=tR_{12}+E_{12}(t),\quad D(t)=H_\perp+tR_{22}+E_{22}(t).
\]
For small $t$, $\norm{H_\perp^{-1}(tR_{22}+E_{22}(t))}\le\frac12$, so the Neumann series shows that $D(t)$ is invertible with $\norm{D(t)^{-1}}\le2\norm{H_\perp^{-1}}$. Hence the Schur complement
\[
S(t)=tR_{11}+E_{11}(t)-X(t)D(t)^{-1}X(t)^T
\]
satisfies $\norm{S(t)-tR_{11}}\le C_4t^2$, because $\norm{X(t)}\le C_5t$. Since $R_{11}$ is the compression of $R$ to $K$, its smallest eigenvalue is at least $\rho$; therefore $S(t)\ge(t\rho-C_4t^2)I>0$ for $0<t<\rho/C_4$. Moreover, the congruence
\[
\begin{pmatrix}I&-XD^{-1}\\0&I\end{pmatrix}H(t)\begin{pmatrix}I&0\\-D^{-1}X^T&I\end{pmatrix}=\begin{pmatrix}S(t)&0\\0&D(t)\end{pmatrix}
\]
shows that $\det H(t)=\det S(t)\det D(t)\ne0$. If $H_0\ge0$, then $H_\perp>0$, hence $D(t)>0$ for small $t$, and by Sylvester's law of inertia $H(t)>0$. If $H_0\le0$, we apply the same argument to $-D_k^2\lambda_n(A-tB_0,k_0)=(-H_0)+tR+O(t^2)$, which shows that $D_k^2\lambda_n(A-tB_0,k_0)<0$ for small $t>0$.
\end{proof}

\section{The generic Morse property of simple bands}\label{sec:Morse}

For $A\in\E$ and $n\ge1$ let
\begin{equation}\label{eq:Mn}
\begin{aligned}
M_n^{\min}(A)&=\Big\{k\in\Tstar:\lambda_n(A,k)=\min_{\Tstar}\lambda_n(A,\cdot)\Big\},\\
M_n^{\max}(A)&=\Big\{k\in\Tstar:\lambda_n(A,k)=\max_{\Tstar}\lambda_n(A,\cdot)\Big\},
\end{aligned}
\end{equation}
which are nonempty and compact by \cref{lem:continuity}, and let
\begin{equation}\label{eq:Sn}
\mathcal S_n^{\min}=\{A\in\E:\lambda_n(A,k)\text{ is simple for every }k\in M_n^{\min}(A)\},
\end{equation}
and define $\mathcal S_n^{\max}$ in the same way with maxima. At points of these sets the band $\lambda_n(A,\cdot)$ is real analytic near $M_n^{\min}(A)$, respectively $M_n^{\max}(A)$, by \cref{lem:analytic}, so its Hessian $D_k^2\lambda_n(A,k)$ is defined there. A \emph{critical point} of $\lambda_n(A,\cdot)$ is a point $k$ at which $\lambda_n(A,k)$ is simple and $\nabla_k\lambda_n(A,k)=0$; it is \emph{nondegenerate} if $D_k^2\lambda_n(A,k)$ is invertible. We shall use the following notion of density, which records that the perturbations can be chosen smooth and small in every $C^j$-norm.

\begin{definition}\label{def:Fdense}
Let $\mathcal S\subset\E$ and $\mathcal N\subset\mathcal S$. We say that $\mathcal N$ is \emph{$\F$-dense in $\mathcal S$} if for every $A\in\mathcal S$ and every neighbourhood $\mathcal W$ of $0$ in $\F$ there is $B\in\mathcal W$ with $A+B\in\mathcal N$.
\end{definition}

Since $\norm{B}_\X\le\norm{B}_{C^1}$, an $\F$-dense subset of $\mathcal S$ is dense in $\mathcal S$ for the topology of $\X$. Moreover, $\F$-density is transitive: if $\mathcal N'$ is $\F$-dense in $\mathcal N$ and $\mathcal N$ is $\F$-dense in $\mathcal S$, then $\mathcal N'$ is $\F$-dense in $\mathcal S$. Indeed, given $\mathcal W$, choose a neighbourhood $\mathcal W_1$ of $0$ with $\mathcal W_1+\mathcal W_1\subset\mathcal W$, then $B_1\in\mathcal W_1$ with $A+B_1\in\mathcal N$, and then $B_2\in\mathcal W_1$ with $A+B_1+B_2\in\mathcal N'$.

\subsection{Openness and the parametric Morse lemma}

\begin{lemma}\label{lem:Sopen}
The sets $\mathcal S_n^{\min}$ and $\mathcal S_n^{\max}$ are open in $\E$. More precisely, if $A\in\mathcal S_n^{\min}$ and $U_1$ is an open set containing $M_n^{\min}(A)$ with $\lambda_n(A,\cdot)$ simple on $\overline{U_1}$, and if $U_0$ is open with $M_n^{\min}(A)\subset U_0\subset\overline{U_0}\subset U_1$, then there is $\delta>0$ such that every $A'\in\E$ with $\norm{A'-A}_{L^\infty}<\delta$ satisfies: $\lambda_n(A',\cdot)$ is simple on $\overline{U_1}$, and $M_n^{\min}(A')\subset U_0$. The same holds for maxima.
\end{lemma}

\begin{proof}
Write $f_A=\lambda_n(A,\cdot)$ and $m_A=\min f_A$. Each $k\in M_n^{\min}(A)$ has a neighbourhood on which $f_A$ is simple, by \cref{lem:analytic}\ref{it:an-a}; since $M_n^{\min}(A)$ is compact, finitely many of these neighbourhoods cover it, and their union contains the closure of a smaller open set $U_1$ containing $M_n^{\min}(A)$; hence sets $U_1$, $U_0$ as in the statement exist. Now fix such $U_1$ and $U_0$. Since $\overline{U_1}$ is compact and simplicity at $(A,k)$ persists on a neighbourhood of $(A,k)$ by \cref{lem:analytic}\ref{it:an-a}, a finite covering argument gives $\delta_1>0$ such that $\lambda_n(A',\cdot)$ is simple on $\overline{U_1}$ whenever $\norm{A'-A}_{L^\infty}<\delta_1$. Next, the set $K=\Tstar\setminus U_0$ is compact and disjoint from $M_n^{\min}(A)$; hence, if $K\ne\emptyset$, $\delta_2:=\min_Kf_A-m_A>0$. By \cref{lem:continuity}\ref{it:cont-c} there is $\delta\in(0,\delta_1]$ such that $\sup_k\abs{f_{A'}(k)-f_A(k)}<\delta_2/3$ whenever $\norm{A'-A}_{L^\infty}<\delta$. For such $A'$ and a fixed $k_*\in M_n^{\min}(A)$ we have $f_{A'}(k)>m_A+2\delta_2/3$ for $k\in K$ and $f_{A'}(k_*)<m_A+\delta_2/3$. Consequently no minimizer of $f_{A'}$ lies in $K$, that is, $M_n^{\min}(A')\subset U_0$, and $\lambda_n(A',\cdot)$ is simple there. This proves the more precise statement, and in particular the openness of $\mathcal S_n^{\min}$. For maxima, the same argument applies to $-f_A$.
\end{proof}

\begin{lemma}[Parametric Morse lemma]\label{lem:parametricMorse}
Let $A\in\E$, let $Q\subset\Tstar$ be compact, and suppose that $\lambda_n(A,\cdot)$ is simple on an open set $O\supset Q$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:pm-a} If $Q\cap\TTR=\emptyset$, then for every neighbourhood $\mathcal W$ of $0$ in $\F$ there is $B\in\mathcal W$ with $A+B\in\E$ such that $\lambda_n(A+B,\cdot)$ is simple on $Q$ and every critical point of $\lambda_n(A+B,\cdot)$ in $Q$ is nondegenerate.
\item\label{it:pm-b} The set of $A'\in\E$ such that $\lambda_n(A',\cdot)$ is simple on $Q$ and every critical point of $\lambda_n(A',\cdot)$ in $Q$ is nondegenerate is open in $\E$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:pm-a} Choose an open set $O'$ with $Q\subset O'\subset\overline{O'}\subset O$. By \cref{lem:analytic} and compactness of $\overline{O'}$, there is $\delta_1>0$ such that $\lambda_n(A',\cdot)$ is simple on $\overline{O'}$ whenever $\norm{A'-A}_{L^\infty}<\delta_1$. Let $Z=\{k\in Q:\nabla_k\lambda_n(A,k)=0\}$. If $Z=\emptyset$, then $B=0$ has the required properties. Suppose therefore that $Z\ne\emptyset$; it is compact. For each $k\in Z$, \cref{thm:transversality} provides $B_{k,1},\dots,B_{k,d}\in\F$ such that the vectors $\nabla_kF_{B_{k,i}}(k)$, $i=1,\dots,d$, form a basis of $\R^d$. By \cref{lem:HF} these vectors depend continuously on the quasimomentum, so they still form a basis at every point of an open neighbourhood $N_k$ of $k$. By compactness, $Z$ is covered by finitely many sets $N_{k^{(1)}},\dots,N_{k^{(p)}}$; let $B_1,\dots,B_N$ be the collection of the corresponding fields $B_{k^{(l)},i}$, and let $N=N_{k^{(1)}}\cup\dots\cup N_{k^{(p)}}$.

For $t\in\R^N$ put $A_t=A+\sum_jt_jB_j$ and $\Phi(t,k)=\nabla_k\lambda_n(A_t,k)$. By \cref{lem:analytic}\ref{it:an-b} and compactness, $\Phi$ is defined and real analytic on $\{\abs t<\tau\}\times O''$ for some $\tau>0$ and some open $O''$ with $\overline{O'}\subset O''\subset O$, where $\tau$ is so small that $\norm{\sum t_jB_j}_{L^\infty}<\delta_1$. By \eqref{eq:HFderiv}, $D_t\Phi(0,k)e_j=\nabla_kF_{B_j}(k)$, so $D_t\Phi(0,k)$ is onto for $k\in N$. Choose an open set $N'$ with $Z\subset N'\subset\overline{N'}\subset N$. Since surjectivity of a linear map is an open condition and $\overline{N'}$ is compact, after decreasing $\tau$ the map $D_t\Phi(t,k)$ is onto for all $\abs t<\tau$ and $k\in\overline{N'}$. On the other hand, $Q\setminus N'$ is compact and contains no zero of $\Phi(0,\cdot)$; hence, by uniform continuity of $\Phi$, after decreasing $\tau$ again, $\Phi(t,k)\ne0$ for all $\abs t<\tau$ and $k\in Q\setminus N'$.

Now apply \cref{lem:sard} in \cref{app:sard} to $\Phi$ on $\{\abs t<\tau\}\times N'$, where $D\Phi$ is onto at every zero because already $D_t\Phi$ is. It follows that for almost every $t$ with $\abs t<\tau$, zero is a regular value of $k\mapsto\Phi(t,k)$ on $N'$. For such $t$, every critical point of $\lambda_n(A_t,\cdot)$ in $Q$ lies in $N'$, by the previous paragraph, and there $D_k\Phi(t,k)=D_k^2\lambda_n(A_t,k)$ is invertible. Finally, since $t\mapsto\sum_jt_jB_j$ is continuous from $\R^N$ to $\F$, there is $\eps\in(0,\tau)$ with $\sum_jt_jB_j\in\mathcal W$ for $\abs t<\eps$, and the set of good $t$ has full measure in $\{\abs t<\eps\}$. Choosing such a $t$ and $B=\sum_jt_jB_j$ proves \ref{it:pm-a}.

\ref{it:pm-b} Let $A_*$ belong to the set in question, and suppose that $A_j\to A_*$ in $\E$ while no $A_j$ belongs to it. Since $\lambda_n(A_*,\cdot)$ is simple on the compact set $Q$, simplicity persists on $Q$ for $A_j$ with $j$ large, by \cref{lem:analytic}\ref{it:an-a} and compactness; hence for large $j$ there is a degenerate critical point $k_j\in Q$ of $\lambda_n(A_j,\cdot)$. Passing to a subsequence, $k_j\to k_*\in Q$. Since $\nabla_k\lambda_n$ and $D_k^2\lambda_n$ are jointly continuous in $(A,k)$ near $(A_*,k_*)$ by \cref{lem:analytic}\ref{it:an-c}, it follows that $\nabla_k\lambda_n(A_*,k_*)=0$ and $\det D_k^2\lambda_n(A_*,k_*)=0$. This contradicts the choice of $A_*$.
\end{proof}

\subsection{Nondegeneracy on compact sets}

For $n\ge1$ and a compact set $K\subset\Tstar$ let
\begin{equation}\label{eq:UNK}
\begin{aligned}
\mathcal U_{n,K}&=\{A\in\E:\lambda_n(A,k)\text{ is simple for every }k\in K\},\\
\mathcal N_{n,K}&=\{A\in\mathcal U_{n,K}:\text{every critical point of }\lambda_n(A,\cdot)\text{ in }K\text{ is nondegenerate}\}.
\end{aligned}
\end{equation}

\begin{proposition}\label{prop:localMorse}
For every $n\ge1$ and every compact $K\subset\Tstar$, the set $\mathcal U_{n,K}$ is open in $\E$, and $\mathcal N_{n,K}$ is open in $\E$ and $\F$-dense in $\mathcal U_{n,K}$.
\end{proposition}

\begin{proof}
\emph{Openness.} Simplicity of $\lambda_n(A,k)$ persists on a neighbourhood of $(A,k)$ by \cref{lem:analytic}\ref{it:an-a}; hence, by compactness of $K$, $\mathcal U_{n,K}$ is open. The set $\mathcal N_{n,K}$ is exactly the set of \cref{lem:parametricMorse}\ref{it:pm-b} with $Q=K$, and it is therefore open.

\emph{Density: preparation.} Let $A\in\mathcal U_{n,K}$, and let $\mathcal W$ be a neighbourhood of $0$ in $\F$. By \cref{lem:analytic}\ref{it:an-a} and compactness, there is an open set $O\supset K$ such that $\lambda_n(A,\cdot)$ is simple on the compact set $\overline O$, and there is $\delta_0\in(0,\alpha_A/2]$ such that $\lambda_n(A',\cdot)$ is simple on $\overline O$ whenever $\norm{A'-A}_{L^\infty}<\delta_0$. Choose a neighbourhood $\mathcal W'$ of $0$ in $\F$ such that $\mathcal W'+\mathcal W'\subset\mathcal W$ and $\norm{B}_{L^\infty}<\delta_0/2$ for $B\in\mathcal W'$. Then $A+B\in\E$ for every $B\in\mathcal W'+\mathcal W'$, because $\E$ contains the $L^\infty$-ball of radius $\alpha_A/2$ about $A$ intersected with $\X$ (\cref{subsec:setting}).

\emph{Step 1: the time-reversal points.} The set $T=\TTR\cap K=\{k_1,\dots,k_p\}$ is finite (possibly empty), and $\lambda_n(A,\cdot)$ is simple at each $k_i$. If $\lambda_n(A,k_i)=0$, then $n=1$ and $k_i=0$ by \cref{lem:fiber}\ref{it:fiber-e}, and $D_k^2\lambda_1(A',0)=2A'^{\hom}>0$ for every $A'\in\E$ by \cref{prop:bottom}; no perturbation is needed at such a point. At every other $k_i$ the eigenvalue $\lambda_n(A',k_i)$ is positive for every $A'$ near $A$: either $k_i\ne0$, and then $\lambda_n(A',k_i)\ge\lambda_1(A',k_i)>0$, or $k_i=0$ and $n\ge2$, and then $\lambda_n(A',0)>0$ because $0$ is a simple eigenvalue of $L_{A'}(0)$. Choose neighbourhoods $\mathcal W_1,\dots,\mathcal W_p$ of $0$ in $\F$ with $\mathcal W_1+\dots+\mathcal W_p\subset\mathcal W'$. We construct inductively $A^{(0)}=A$ and $A^{(i)}=A^{(i-1)}+t_iB_{0,i}$ with $t_iB_{0,i}\in\mathcal W_i$, such that $D_k^2\lambda_n(A^{(i)},k_l)$ is nonsingular for $l\le i$. Given $A^{(i-1)}$, the eigenvalue $\lambda_n(A^{(i-1)},k_i)$ is simple and, unless it is the zero mode treated above, positive; hence \cref{cor:TRnondeg} provides $B_{0,i}\in\F$ such that $D_k^2\lambda_n(A^{(i-1)}+tB_{0,i},k_i)$ is nonsingular for all small $t>0$. Since nonsingularity of $D_k^2\lambda_n(\cdot,k_l)$ for $l<i$ is an open condition in the coefficient by \cref{lem:analytic}\ref{it:an-c}, and since $tB_{0,i}\to0$ in $\F$ as $t\to0$, we may choose $t_i>0$ so small that $t_iB_{0,i}\in\mathcal W_i$ and the nonsingularity at $k_1,\dots,k_{i-1}$ is preserved. After $p$ steps we obtain $A^{(1)}:=A^{(p)}=A+B^{(1)}$ with $B^{(1)}\in\mathcal W'$ and $D_k^2\lambda_n(A^{(1)},k_i)$ nonsingular for all $k_i\in T$. By joint continuity of the Hessian, there are disjoint open balls $W_i\ni k_i$ with $\overline{W_i}\subset O$, and $\delta_1>0$, such that $D_k^2\lambda_n(A',k)$ is nonsingular for all $k\in\overline W$, $W:=\bigcup_iW_i$, and all $A'$ with $\norm{A'-A^{(1)}}_{L^\infty}<\delta_1$. (If $T=\emptyset$, put $W=\emptyset$.)

\emph{Step 2: the remaining region.} Put $Q=K\setminus W$. This set is compact, it is contained in $O$, where $\lambda_n(A^{(1)},\cdot)$ is simple, and it contains no point of $\TTR$, because every point of $\TTR\cap K$ lies in $T\subset W$. Choose a neighbourhood $\mathcal W''\subset\mathcal W'$ of $0$ in $\F$ with $\norm{B}_{L^\infty}<\delta_1$ for $B\in\mathcal W''$. By \cref{lem:parametricMorse}\ref{it:pm-a} there is $B^{(2)}\in\mathcal W''$ such that every critical point of $\lambda_n(A^{(1)}+B^{(2)},\cdot)$ in $Q$ is nondegenerate.

\emph{Step 3: conclusion.} Put $B=B^{(1)}+B^{(2)}\in\mathcal W'+\mathcal W'\subset\mathcal W$ and $A'=A+B$. Since $\norm{B}_{L^\infty}<\delta_0$, the band $\lambda_n(A',\cdot)$ is simple on $\overline O\supset K$, so $A'\in\mathcal U_{n,K}$. A critical point of $\lambda_n(A',\cdot)$ in $K$ lies either in $W$, where the Hessian is nonsingular because $\norm{A'-A^{(1)}}_{L^\infty}<\delta_1$, or in $Q$, where it is nondegenerate by Step~2. Therefore $A'\in\mathcal N_{n,K}$.
\end{proof}

\subsection{Simple extrema}

\begin{theorem}\label{thm:Morse}
For every $n\ge1$, the set
\begin{equation}\label{eq:Nn}
\mathcal N_n^{\min}=\{A\in\mathcal S_n^{\min}:D_k^2\lambda_n(A,k)>0\text{ for every }k\in M_n^{\min}(A)\}
\end{equation}
is open in $\E$ and $\F$-dense in $\mathcal S_n^{\min}$. Likewise, the set $\mathcal N_n^{\max}$ of $A\in\mathcal S_n^{\max}$ with $D_k^2\lambda_n(A,k)<0$ for every $k\in M_n^{\max}(A)$ is open in $\E$ and $\F$-dense in $\mathcal S_n^{\max}$. Moreover, for $A\in\mathcal N_n^{\min}$ the set $M_n^{\min}(A)$ is finite, and for $A\in\mathcal N_n^{\max}$ the set $M_n^{\max}(A)$ is finite.
\end{theorem}

\begin{proof}
We treat minima in detail and explain at the end of the proof what changes for maxima.

\emph{Finiteness and openness.} Let $A\in\mathcal N_n^{\min}$ and write $f_A=\lambda_n(A,\cdot)$. For each $k_*\in M_n^{\min}(A)$, joint continuity of the Hessian (\cref{lem:analytic}\ref{it:an-c}) gives $r>0$ and $c>0$ such that $f_A$ is simple and $D_k^2f_A\ge cI$ on the closed ball $\overline{B_{2r}(k_*)}$, which we take so small that it is a Euclidean ball in a chart of $\Tstar$; hence $f_A$ is strictly convex there, and $k_*$ is the only critical point in this ball. Consequently every point of the compact set $M_n^{\min}(A)$ is isolated, so $M_n^{\min}(A)=\{k_1,\dots,k_p\}$ is finite. Shrinking the radii, we may assume that the closed balls $\overline{B_{r_i}(k_i)}$ are disjoint, that $f_A$ is simple on them, and that $D_k^2f_A\ge c_iI$ on $\overline{B_{2r_i}(k_i)}$. Put $V=\bigcup_iB_{r_i}(k_i)$ and $c=\min_ic_i$. By \cref{lem:Sopen} (with $U_0=V$) and by the joint continuity of the Hessian on the compact set $\overline V$, there is $\delta>0$ such that every $A'$ with $\norm{A'-A}_{L^\infty}<\delta$ has $M_n^{\min}(A')\subset V$, has $\lambda_n(A',\cdot)$ simple on $\overline V$, and has $D_k^2\lambda_n(A',k)\ge\frac c2I$ on $\overline V$. Every such $A'$ belongs to $\mathcal N_n^{\min}$. Hence $\mathcal N_n^{\min}$ is open.

\emph{Density.} Let $A\in\mathcal S_n^{\min}$, and let $\mathcal W$ be a neighbourhood of $0$ in $\F$. By \cref{lem:Sopen} choose open sets $U_0,U_1$ with $M_n^{\min}(A)\subset U_0\subset\overline{U_0}\subset U_1$ and $\lambda_n(A,\cdot)$ simple on $\overline{U_1}$, and $\delta_0>0$ such that every $A'$ with $\norm{A'-A}_{L^\infty}<\delta_0$ has $\lambda_n(A',\cdot)$ simple on $\overline{U_1}$ and $M_n^{\min}(A')\subset U_0$. Put $K=\overline{U_0}$, so that $A\in\mathcal U_{n,K}$. By \cref{prop:localMorse}, applied with the neighbourhood $\mathcal W\cap\{B:\norm{B}_{L^\infty}<\delta_0\}$, there is $B$ in this neighbourhood with $A'=A+B\in\mathcal N_{n,K}$. Then $M_n^{\min}(A')\subset U_0\subset K$, and $\lambda_n(A',\cdot)$ is simple on $K$. Every minimizer is a critical point in $K$, so its Hessian is nonsingular; since the Hessian of a $C^2$ function at an interior minimum is positive semidefinite, it is positive definite. Therefore $A'\in\mathcal N_n^{\min}$, which proves $\F$-density.

\emph{Maxima.} The proof for $\mathcal N_n^{\max}$ is the same, with $M_n^{\min}$ replaced by $M_n^{\max}$, $\mathcal S_n^{\min}$ by $\mathcal S_n^{\max}$, and \cref{lem:Sopen} applied to maxima. In the openness part the lower bound $D_k^2f_A\ge c_iI$ becomes the upper bound $D_k^2f_A\le-c_iI$, and strict convexity becomes strict concavity. In the density part, \cref{prop:localMorse} only produces \emph{nonsingular} Hessians, and the sign is recovered at the end: every maximizer of $\lambda_n(A',\cdot)$ is a critical point in $K$, so its Hessian is nonsingular, and since the Hessian of a $C^2$ function at an interior maximum is negative semidefinite, a nonsingular Hessian there is negative definite. Hence $A'\in\mathcal N_n^{\max}$.
\end{proof}

\subsection{A Baire category lemma and the proof of Theorem B}

\begin{lemma}\label{lem:baire}
Let $J$ be a countable index set, and for each $j\in J$ let $\mathcal S_j\subset\E$ be open and let $\mathcal N_j\subset\mathcal S_j$ be open in $\E$ and $\F$-dense in $\mathcal S_j$. Let $\mathcal R$ be the set of $A\in\E$ such that $A\in\mathcal N_j$ for every $j$ with $A\in\mathcal S_j$. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:baire-a} $\mathcal R$ contains a dense $G_\delta$ subset of $\E$;
\item\label{it:baire-b} for every $A\in\E$, the set $\{B\in\F_A:A+B\in\mathcal R\}$ contains a dense $G_\delta$ subset of the open set $\F_A=\{B\in\F:A+B\in\E\}$ of $\F$; in particular, for every $\eps>0$ and $j\in\N$ there is $B\in\F$ with $\norm{B}_{C^j}<\eps$ and $A+B\in\mathcal R$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:baire-a} For $j\in J$ put $\mathcal O_j=\mathcal N_j\cup(\E\setminus\overline{\mathcal S_j})$, the closure being taken in $\E$. This set is open, because $\mathcal N_j$ and $\E\setminus\overline{\mathcal S_j}$ are open. It is also dense. Indeed, let $\mathcal U\subset\E$ be nonempty and open. If $\mathcal U\cap\mathcal S_j\ne\emptyset$, then $\mathcal U\cap\mathcal S_j$ is a nonempty open subset of $\mathcal S_j$, and since $\mathcal N_j$ is dense in $\mathcal S_j$ (an $\F$-dense set is dense), $\mathcal U$ meets $\mathcal N_j$. If $\mathcal U\cap\mathcal S_j=\emptyset$, then $\mathcal U\cap\overline{\mathcal S_j}=\emptyset$ because $\mathcal U$ is open, and so $\mathcal U\subset\E\setminus\overline{\mathcal S_j}$. Consequently, since $\E$ is a Baire space, $\bigcap_j\mathcal O_j$ is a dense $G_\delta$ subset of $\E$. Finally, if $A\in\bigcap_j\mathcal O_j$ and $A\in\mathcal S_j$, then $A\notin\E\setminus\overline{\mathcal S_j}$, hence $A\in\mathcal N_j$; thus $\bigcap_j\mathcal O_j\subset\mathcal R$.

\ref{it:baire-b} Fix $A\in\E$. The map $\iota_A:\F\to\X$, $\iota_A(B)=A+B$, is continuous because $\norm{B}_\X\le\norm{B}_{C^1}$. Hence $\F_A=\iota_A^{-1}(\E)$ is an open subset of the Fr\'echet space $\F$, and it contains $0$. Since $\F$ is completely metrizable, it is a Baire space, and so is its open subset $\F_A$. For $j\in J$ put
\[
\mathcal O_j^A=\iota_A^{-1}(\mathcal N_j)\cup\big(\F_A\setminus\overline{\iota_A^{-1}(\mathcal S_j)}\big),
\]
the closure being taken in $\F_A$. This set is open, because $\iota_A$ is continuous and $\mathcal N_j$ is open. It is also dense in $\F_A$. Indeed, let $\mathcal U\subset\F_A$ be nonempty and open. If $\mathcal U$ meets $\iota_A^{-1}(\mathcal S_j)$ at some $B_0$, then there is a neighbourhood $\mathcal W$ of $0$ in $\F$ with $B_0+\mathcal W\subset\mathcal U$, and since $A+B_0\in\mathcal S_j$, the $\F$-density of $\mathcal N_j$ in $\mathcal S_j$ gives $B\in\mathcal W$ with $A+B_0+B\in\mathcal N_j$, so that $B_0+B\in\mathcal U\cap\mathcal O_j^A$. If $\mathcal U$ does not meet $\iota_A^{-1}(\mathcal S_j)$, then it does not meet its closure, and $\mathcal U\subset\mathcal O_j^A$. Consequently $\bigcap_j\mathcal O_j^A$ is a dense $G_\delta$ subset of $\F_A$. Moreover, if $B\in\bigcap_j\mathcal O_j^A$ and $A+B\in\mathcal S_j$, then $B\notin\F_A\setminus\overline{\iota_A^{-1}(\mathcal S_j)}$, hence $A+B\in\mathcal N_j$; thus $A+B\in\mathcal R$. Finally, the set $\{B\in\F_A:\norm{B}_{C^j}<\eps\}$ is open and nonempty, so it meets the dense set $\bigcap_j\mathcal O_j^A$.
\end{proof}

\begin{proof}[Proof of Theorem~B]
Let $\mathcal K$ be the countable family of images in $\Tstar$ of closed Euclidean balls in $\R^d$ with rational centres and rational radii; every point of $\Tstar$ has arbitrarily small neighbourhoods belonging to $\mathcal K$. Apply \cref{lem:baire} with $J=\N\times\mathcal K$, $\mathcal S_{(n,K)}=\mathcal U_{n,K}$ and $\mathcal N_{(n,K)}=\mathcal N_{n,K}$; the hypotheses hold by \cref{prop:localMorse}. Let $A\in\mathcal R$, and let $k$ be a critical point of $\lambda_n(A,\cdot)$. By \cref{lem:analytic}\ref{it:an-a}, $\lambda_n(A,\cdot)$ is simple on a neighbourhood of $k$, and so there is $K\in\mathcal K$ with $k\in K$ on which $\lambda_n(A,\cdot)$ is simple. Hence $A\in\mathcal U_{n,K}$, and therefore $A\in\mathcal N_{n,K}$; that is, every critical point of $\lambda_n(A,\cdot)$ in $K$, in particular $k$, is nondegenerate. Thus $\mathcal R\subset\mathcal G_{\mathrm M}$, and both assertions of Theorem~B follow from \cref{lem:baire}.
\end{proof}

\section{Separation of extremal values modulo time reversal}\label{sec:separation}

The \emph{time-reversal orbit} of $k\in\Tstar$ is the set $\{k,-k\}$; it consists of one point if and only if $k\in\TTR$.

\begin{lemma}\label{lem:evenness}
Let $A\in\E$, $n\ge1$ and $k\in\Tstar$. Then $\lambda_n(A,-k)=\lambda_n(A,k)$. If moreover $\lambda_n(A,k)$ is simple with Bloch wave $\psi$, then $\overline\psi$ is a Bloch wave for $\lambda_n(A,-k)$ and $G_A(-k)=G_A(k)$. Consequently $M_n^{\min}(A)$ and $M_n^{\max}(A)$ are invariant under $k\mapsto-k$.
\end{lemma}

\begin{proof}
Let $Cv=\overline v$ on $L^2(\Y)$; it is antiunitary and maps $\Hper$ onto itself. Since $D_{-k}\overline v=\overline{D_kv}$ and $A$ is real, $a_{A,-k}(Cv,Cw)=\overline{a_{A,k}(v,w)}$. Hence, exactly as in the proof of \cref{lem:realgauge} (which is the case $k_0=0$ there), $L_A(-k)=CL_A(k)C^{-1}$, so the two operators have the same eigenvalues with the same multiplicities, and $C$ maps eigenvectors to eigenvectors. Consequently, if $u$ is a normalized eigenvector of $L_A(k)$ for $\lambda_n(A,k)$, then $\overline u$ is one of $L_A(-k)$, with Bloch wave $e^{-ik\cdot x}\overline u=\overline\psi$. Therefore $G_A(-k)=\Re(\overline{\nabla\psi}\otimes\nabla\psi)$, which is the transpose of $G_A(k)$ and hence equal to it.
\end{proof}

The following rigidity statement is the key to separating extremal values. For simple eigenvalues $\lambda_{n_1}(A,k_1)$ and $\lambda_{n_2}(A,k_2)$ we write $G^{(1)}$ and $G^{(2)}$ for the fields \eqref{eq:G} computed with the respective Bloch waves.

\begin{proposition}\label{prop:Gseparation}
Let $A\in\E$, let $k_1,k_2\in\Tstar$ and $n_1,n_2\ge1$, and suppose that $\lambda_{n_1}(A,k_1)$ and $\lambda_{n_2}(A,k_2)$ are simple, equal to the same number $\lambda>0$, and that $\nabla_k\lambda_{n_i}(A,k_i)=0$ for $i=1,2$. If $G^{(1)}=G^{(2)}$ almost everywhere, then $k_2\in\{k_1,-k_1\}$.
\end{proposition}

\begin{proof}
Write the Bloch waves as $\psi_1=a+ib$ and $\psi_2=c+id$ with $a,b,c,d$ real. By \cref{lem:blochsolution}, both are $C^1$ weak solutions of $-\operatorname{div}(A\nabla f)=\lambda f$ on $\R^d$, and so are their complex conjugates. Since $G^{(1)}$ and $G^{(2)}$ are continuous and periodic, they coincide everywhere on $\R^d$. In terms of the real $d\times2$ matrices $X=(\nabla a\ \ \nabla b)$ and $Z=(\nabla c\ \ \nabla d)$, \eqref{eq:G} reads $G^{(1)}=\nabla a\otimes\nabla a+\nabla b\otimes\nabla b=XX^T$ and $G^{(2)}=ZZ^T$, so that
\begin{equation}\label{eq:XXZZ}
XX^T=ZZ^T\qquad\text{on }\R^d .
\end{equation}

\emph{Case 1: at least one of $k_1,k_2$ is not in $\TTR$.} By symmetry of the hypotheses we may assume that $k_1\notin\TTR$. By \cref{lem:ranktwo}, which applies because $k_1$ is a stationary point with a simple positive eigenvalue, there is a ball $U$ on which $\rank X=2$. Fix $x\in U$. Since $\Ran Z=\Ran ZZ^T=\Ran XX^T=\Ran X$, we have $Z=XO$ with $O=(X^TX)^{-1}X^TZ$, a real $2\times2$ matrix depending continuously on $x$. Substituting into \eqref{eq:XXZZ} gives $X(OO^T-I)X^T=0$, and multiplying on the left by $(X^TX)^{-1}X^T$ and on the right by $X(X^TX)^{-1}$ yields $OO^T=I$. Hence $O(x)$ is orthogonal for every $x\in U$, and since $\det O$ is continuous with values in $\{\pm1\}$ and $U$ is connected, $\det O\equiv\epsilon$ is constant on $U$.

Fix $x_0\in U$. As in the proof of \cref{lem:tensorrigidity}, after relabelling coordinates the map $\Phi(x)=(a(x),b(x),x_3,\dots,x_d)$ is a $C^1$ diffeomorphism from an open neighbourhood $W\subset U$ of $x_0$ onto an open cube $Q$. Put $\tilde c=c\circ\Phi^{-1}$ and $\tilde d=d\circ\Phi^{-1}$. By the chain rule, $\nabla_xc=D\Phi^T\nabla_y\tilde c$, $\nabla_xd=D\Phi^T\nabla_y\tilde d$, $\nabla_xa=D\Phi^Te_1$ and $\nabla_xb=D\Phi^Te_2$. Hence the identity $Z=XO$ becomes, after cancelling the invertible matrix $D\Phi^T$,
\[
\big(\nabla_y\tilde c\ \ \nabla_y\tilde d\big)=(e_1\ \ e_2)\,O .
\]
Consequently $\partial_{y_j}\tilde c=\partial_{y_j}\tilde d=0$ for $j\ge3$, so $\tilde c$ and $\tilde d$ depend only on $w=y_1+iy_2$, and the Jacobian matrix of the $C^1$ map $(y_1,y_2)\mapsto(\tilde c,\tilde d)$ equals $O^T$, which is orthogonal with determinant $\epsilon$ at every point. Let $F=\tilde c+i\tilde d$, regarded as a $C^1$ function of $w$ on the square $Q'$, the projection of $Q$ onto the $(y_1,y_2)$-plane.

Suppose first that $\epsilon=1$. Then the Jacobian matrix is a rotation, so $\partial_{y_1}\tilde c=\partial_{y_2}\tilde d$ and $\partial_{y_2}\tilde c=-\partial_{y_1}\tilde d$; these are the Cauchy--Riemann equations, and hence $F$ is holomorphic on $Q'$ with $\abs{F'}=1$. Since a holomorphic function of constant modulus on a connected open set is constant, $F'\equiv e^{i\theta}$ for some $\theta\in\R$, and therefore $F(w)=e^{i\theta}w+C_0$ for a constant $C_0$. Returning to the variable $x$, this says that $\psi_2=e^{i\theta}\psi_1+C_0$ on $W$. Suppose next that $\epsilon=-1$. Then the Jacobian matrix is a reflection, so $\partial_{y_1}\tilde c=-\partial_{y_2}\tilde d$ and $\partial_{y_2}\tilde c=\partial_{y_1}\tilde d$; these are the Cauchy--Riemann equations for $\overline F=\tilde c-i\tilde d$, and the same argument gives $\overline F(w)=e^{-i\theta}w+\overline{C_0}$, that is, $\psi_2=e^{i\theta}\,\overline{\psi_1}+C_0$ on $W$.

In both cases, let $\phi=e^{i\theta}\psi_1$ if $\epsilon=1$ and $\phi=e^{i\theta}\overline{\psi_1}$ if $\epsilon=-1$. Then $f=\psi_2-\phi$ is a weak solution of $-\operatorname{div}(A\nabla f)=\lambda f$ on $\R^d$ and equals the constant $C_0$ on $W$. Testing the equation with $\varphi\in C_c^\infty(W)$ gives $\lambda C_0\int\varphi\dd x=0$, and since $\lambda>0$ we obtain $C_0=0$. By \cref{thm:UCP}, $f\equiv0$, that is, $\psi_2=\phi$ on $\R^d$. Now compare Floquet multipliers: $\psi_2(x+\gamma)=e^{ik_2\cdot\gamma}\psi_2(x)$, while $\phi(x+\gamma)=e^{\epsilon ik_1\cdot\gamma}\phi(x)$. Choosing $x$ with $\psi_2(x)\ne0$, we get $e^{ik_2\cdot\gamma}=e^{\epsilon ik_1\cdot\gamma}$ for every $\gamma\in\Gamma$, that is, $k_2-\epsilon k_1\in\Gamma^*$. Hence $k_2=k_1$ or $k_2=-k_1$ in $\Tstar$.

\emph{Case 2: $k_1,k_2\in\TTR$.} By \cref{lem:realgauge}\ref{it:rg-c}, the Bloch waves may be taken real, $\psi_1=u_1$ and $\psi_2=u_2$, since $G^{(i)}$ does not depend on the choice of the unimodular factor. Then \eqref{eq:XXZZ} reads $\nabla u_1\otimes\nabla u_1=\nabla u_2\otimes\nabla u_2$. The function $u_1$ is not constant, because a constant solution of $-\operatorname{div}(A\nabla f)=\lambda f$ with $\lambda>0$ vanishes; hence the open set $\{\nabla u_1\ne0\}$ is nonempty, and we choose a ball $W$ in it. On $W$, applying both sides of this identity to the vector $\nabla u_1$ gives $\abs{\nabla u_1}^2\nabla u_1=(\nabla u_2\cdot\nabla u_1)\nabla u_2$, so $\nabla u_2$ is parallel to $\nabla u_1$; and taking traces gives $\abs{\nabla u_2}=\abs{\nabla u_1}$. Hence $\nabla u_2=\sigma\nabla u_1$ with $\sigma=\nabla u_2\cdot\nabla u_1/\abs{\nabla u_1}^2$, a continuous function with $\sigma^2=1$. Hence $\sigma$ is a constant $\pm1$ on the connected set $W$, and $u_2-\sigma u_1$ is constant on $W$. As in Case~1, this constant vanishes because $\lambda>0$, and \cref{thm:UCP} gives $u_2=\sigma u_1$ on $\R^d$. Comparing Floquet multipliers, $e^{ik_2\cdot\gamma}=e^{ik_1\cdot\gamma}$ for all $\gamma$, so $k_2=k_1$ in $\Tstar$.
\end{proof}

\begin{remark}\label{rem:sharpseparation}
The conclusion of \cref{prop:Gseparation} cannot be improved: by \cref{lem:evenness}, the pair $k$, $-k$ always has the same eigenvalue and the same field $G_A$. Consequently no coefficient perturbation can separate the values of a band at $k$ and $-k$.
\end{remark}

\begin{theorem}\label{thm:singleorbit}
For $n\ge1$ let $\mathcal P_n^{\min}$ be the set of $A\in\mathcal N_n^{\min}$ for which $M_n^{\min}(A)$ is a single time-reversal orbit, and define $\mathcal P_n^{\max}\subset\mathcal N_n^{\max}$ in the same way. Then $\mathcal P_n^{\min}$ is open in $\E$ and $\F$-dense in $\mathcal S_n^{\min}$, and $\mathcal P_n^{\max}$ is open in $\E$ and $\F$-dense in $\mathcal S_n^{\max}$.
\end{theorem}

\begin{proof}
We treat minima; the case of maxima is identical, with minima of values replaced by maxima and the inequalities between first derivatives reversed. Write $f_A=\lambda_n(A,\cdot)$.

\emph{Openness.} Let $A\in\mathcal P_n^{\min}$, so that $M_n^{\min}(A)=\{k_0,-k_0\}$. In the openness part of the proof of \cref{thm:Morse} we may take the balls about $k_0$ and $-k_0$ to have the same radius $r$; then the ball about $-k_0$ is the image of the ball about $k_0$ under $k\mapsto-k$, and the two balls coincide if $k_0\in\TTR$ and are disjoint otherwise. That proof gives $\delta>0$ such that every $A'$ with $\norm{A'-A}_{L^\infty}<\delta$ lies in $\mathcal N_n^{\min}$, has $M_n^{\min}(A')\subset B_r(k_0)\cup B_r(-k_0)$, and has $D_k^2f_{A'}\ge\frac c2I$ on these balls. A function with positive definite Hessian on a ball has at most one critical point there: if $k\ne k'$ were two of them, then $(\nabla f(k')-\nabla f(k))\cdot(k'-k)=\int_0^1(k'-k)\cdot D^2f(k+s(k'-k))(k'-k)\dd s>0$, which is impossible. Hence $M_n^{\min}(A')$, which is nonempty and invariant under $k\mapsto-k$ by \cref{lem:evenness}, contains at most one point in each ball. If $k_0\in\TTR$, the single ball contains exactly one minimizer, which is therefore fixed by $k\mapsto-k$, and $M_n^{\min}(A')$ is one orbit. If $k_0\notin\TTR$, the minimizers are $k\in B_r(k_0)$ and $-k\in B_r(-k_0)$, and again $M_n^{\min}(A')$ is one orbit. Thus $\mathcal P_n^{\min}$ is open.

\emph{Density.} By \cref{thm:Morse} and the transitivity of $\F$-density, it suffices to show that $\mathcal P_n^{\min}$ is $\F$-dense in $\mathcal N_n^{\min}$. Let $A\in\mathcal N_n^{\min}$. By \cref{thm:Morse,lem:evenness}, $M_n^{\min}(A)$ is a finite union of $q\ge1$ distinct time-reversal orbits. We show: if $q\ge2$, then for every neighbourhood $\mathcal W$ of $0$ in $\F$ there is $B\in\mathcal W$ such that $A+B\in\mathcal N_n^{\min}$ and $M_n^{\min}(A+B)$ consists of at most $q-1$ orbits. Applying this at most $q-1$ times, with neighbourhoods $\mathcal W_1,\dots,\mathcal W_{q-1}$ satisfying $\mathcal W_1+\dots+\mathcal W_{q-1}\subset\mathcal W$, proves the density.

So let $q\ge2$, and choose representatives $k_1,\dots,k_q$ of the orbits. The minimum value $m=\min f_A$ is positive, for otherwise $n=1$ and $M_1^{\min}(A)=\{0\}$ by \cref{lem:fiber}\ref{it:fiber-e}, so that $q=1$. Hence \cref{prop:Gseparation} applies to $k_1$ and $k_2$, which are simple critical points with the same value $m>0$ lying in different orbits, and shows that $G_A(k_1)-G_A(k_2)$ does not vanish almost everywhere. By \cref{lem:fundamental} there is $B_0\in\F$ with
\[
\int_\Y B_0:\big(G_A(k_1)-G_A(k_2)\big)\dd x\ne0 .
\]

For each $i$, the map $(t,k)\mapsto\nabla_k\lambda_n(A+tB_0,k)$ is real analytic near $(0,k_i)$ by \cref{lem:analytic}, and its derivative in $k$ at $(0,k_i)$ is the invertible matrix $D_k^2f_A(k_i)$. By the implicit function theorem there is a real-analytic curve $t\mapsto k_i(t)$ with $k_i(0)=k_i$ and $\nabla_k\lambda_n(A+tB_0,k_i(t))=0$. Put $e_i(t)=\lambda_n(A+tB_0,k_i(t))$. By the chain rule, the stationarity of $k_i(t)$ and \eqref{eq:HF},
\[
e_i'(0)=\frac{\partial}{\partial t}\lambda_n(A+tB_0,k_i)\Big|_{t=0}+\nabla_kf_A(k_i)\cdot k_i'(0)=\int_\Y B_0:G_A(k_i)\dd x .
\]
Consequently $e_1'(0)\ne e_2'(0)$. Let $\mu=\min_ie_i'(0)$ and $I_0=\{i:e_i'(0)=\mu\}$; then $I_0$ is a proper subset of $\{1,\dots,q\}$.

Now take the balls $B_r(\pm k_i)$ and $\delta>0$ from the openness part of the proof of \cref{thm:Morse}, with equal radii for $k_i$ and $-k_i$. For $t>0$ so small that $\norm{tB_0}_{L^\infty}<\delta$ and $k_i(t)\in B_r(k_i)$ for every $i$, the coefficient $A+tB_0$ lies in $\mathcal N_n^{\min}$, its minimizers lie in $\bigcup_iB_r(\pm k_i)$, and in each of these balls it has exactly one critical point, namely $\pm k_i(t)$, at which, by \cref{lem:evenness}, it takes the value $e_i(t)$. Hence $\min f_{A+tB_0}=\min_ie_i(t)$, and the minimizers are those $\pm k_i(t)$ with $e_i(t)=\min_le_l(t)$. Moreover, by Taylor's formula there is $C$ with $\abs{e_i(t)-m-te_i'(0)}\le Ct^2$ for all $i$ and small $t$; hence, if $i\notin I_0$ and $l\in I_0$, then $e_i(t)-e_l(t)\ge t(e_i'(0)-\mu)-2Ct^2>0$ for small $t>0$. Consequently, for small $t>0$, the minimizers of $f_{A+tB_0}$ belong to the orbits $\{\pm k_i(t)\}$ with $i\in I_0$, which are at most $q-1$ in number. Choosing such a $t$ with $tB_0\in\mathcal W$ completes the inductive step.
\end{proof}

\section{Spectral gap edges: proof of Theorem A}\label{sec:residual}

\subsection{Gaps containing a fixed interval}

For rational numbers $0<r<s$ let $I=[r,s]$ and
\begin{equation}\label{eq:VI}
\mathcal V_I=\{A\in\E:\ [r,s]\cap\spec L_A=\emptyset\}.
\end{equation}
Since $\spec L_A\subset[0,\infty)$ contains $0$ and is unbounded above (\cref{lem:fiber,prop:spectrum}), $A\in\mathcal V_I$ if and only if $[r,s]$ is contained in a spectral gap of $L_A$ in the sense of \cref{def:gap}.

\begin{lemma}\label{lem:VI}
Let $A\in\mathcal V_I$. Then the number $m=m_I(A)$ of indices $n$ with $\lambda_n(A,k)<r$ is finite, positive and independent of $k\in\Tstar$, and the spectral gap of $L_A$ containing $I$ is
\begin{equation}\label{eq:gapI}
(a,b),\qquad a=\max_{\Tstar}\lambda_m(A,\cdot),\qquad b=\min_{\Tstar}\lambda_{m+1}(A,\cdot).
\end{equation}
Moreover, $\mathcal V_I$ is open in $\E$, and $m_I$ is locally constant on $\mathcal V_I$.
\end{lemma}

\begin{proof}
Fix $n$. Since no $\lambda_n(A,k)$ lies in $[r,s]$, the set $\{k:\lambda_n(A,k)<r\}$ coincides with $\{k:\lambda_n(A,k)\le s\}$; by continuity (\cref{lem:continuity}) the first set is open and the second is closed. As $\Tstar$ is connected, the set is either empty or all of $\Tstar$. Consequently the number of indices with $\lambda_n(A,k)<r$ does not depend on $k$; it is finite by \cref{lem:fiber}\ref{it:fiber-c} and positive because $\lambda_1(A,0)=0<r$. Thus $\lambda_n(A,k)<r$ for $n\le m$ and $\lambda_n(A,k)>s$ for $n\ge m+1$, for all $k$. By compactness, $a=\max\lambda_m(A,\cdot)<r$ and $b=\min\lambda_{m+1}(A,\cdot)>s$. Since $\lambda_n\le\lambda_m\le a$ for $n\le m$ and $\lambda_n\ge\lambda_{m+1}\ge b$ for $n\ge m+1$, \cref{prop:spectrum} shows that $(a,b)\cap\spec L_A=\emptyset$ and $a,b\in\spec L_A$, which proves \eqref{eq:gapI}.

Next, put $\delta=\frac12\min(r-a,b-s)>0$. By \cref{lem:continuity}\ref{it:cont-c} there is a neighbourhood of $A$ in $\E$ on which $\sup_k\abs{\lambda_m(A',k)-\lambda_m(A,k)}<\delta$ and $\sup_k\abs{\lambda_{m+1}(A',k)-\lambda_{m+1}(A,k)}<\delta$. For $A'$ in this neighbourhood, $\lambda_n(A',k)\le\lambda_m(A',k)<a+\delta<r$ for $n\le m$, and $\lambda_n(A',k)\ge\lambda_{m+1}(A',k)>b-\delta>s$ for $n\ge m+1$. Hence $[r,s]\cap\spec L_{A'}=\emptyset$ by \cref{prop:spectrum}, so $A'\in\mathcal V_I$, and moreover $m_I(A')=m$.
\end{proof}

\begin{lemma}\label{lem:simpleedge}
Let $A\in\mathcal V_I$, let $m=m_I(A)$, and let $(a,b)$ be as in \eqref{eq:gapI}. Then the lower edge $a$ is simple in the sense of \cref{def:gap} if and only if $A\in\mathcal S_m^{\max}$, and the upper edge $b$ is simple if and only if $A\in\mathcal S_{m+1}^{\min}$. In that case $a$ is attained only by $\lambda_m$, and $b$ only by $\lambda_{m+1}$.
\end{lemma}

\begin{proof}
Suppose that $\lambda_n(A,k)=a$ for some $n$ and $k$. Then $n\le m$, because $\lambda_n\ge\lambda_{m+1}\ge b>a$ for $n\ge m+1$. Hence $a=\lambda_n(A,k)\le\lambda_m(A,k)\le a$, so $k\in M_m^{\max}(A)$ and $\lambda_n(A,k)=\lambda_m(A,k)$. Consequently the indices attaining $a$ are $m$ together with those $n<m$ for which $\lambda_n(A,k)=\lambda_m(A,k)$ at some $k\in M_m^{\max}(A)$. Therefore $a$ is attained by $m$ alone if and only if $\lambda_{m-1}(A,k)<\lambda_m(A,k)$ for every $k\in M_m^{\max}(A)$ (this condition is void if $m=1$). Since $\lambda_{m+1}(A,k)\ge b>a=\lambda_m(A,k)$ for such $k$, this is equivalent to the simplicity of $\lambda_m(A,k)$ for every $k\in M_m^{\max}(A)$, that is, to $A\in\mathcal S_m^{\max}$. The argument for $b$ is symmetric.
\end{proof}

Define
\begin{align*}
\mathcal D_I&=\{A\in\mathcal V_I:\ \text{both edges of the gap containing }I\text{ are simple}\},\\
\mathcal N_I&=\{A\in\mathcal D_I:\ \text{both edges are nondegenerate and attained on a single time-reversal orbit}\}.
\end{align*}
By \cref{lem:VI,lem:simpleedge}, on each of the open sets $\mathcal V_I^m=\{A\in\mathcal V_I:m_I(A)=m\}$ we have
\begin{equation}\label{eq:DINI}
\mathcal D_I\cap\mathcal V_I^m=\mathcal V_I^m\cap\mathcal S_m^{\max}\cap\mathcal S_{m+1}^{\min},\qquad\mathcal N_I\cap\mathcal V_I^m=\mathcal V_I^m\cap\mathcal P_m^{\max}\cap\mathcal P_{m+1}^{\min}.
\end{equation}

\subsection{Generic simplicity}

The simplicity input is the following theorem of Sivaji Ganesh and Tewary, who adapted the method of Klopp and Ralston \cite{KR00} to divergence-form operators.

\begin{theorem}[{\cite[Theorem~1.4 and \S4]{SGT20}}]\label{thm:SGT}
Let $A\in\E$, and let $e$ be an edge of a spectral gap of $L_A$ that is not simple. Then there are $B\in\F$ and $t_0>0$ such that, for every $t\in(0,t_0)$, the corresponding edge of the corresponding gap of $L_{A-tB}$ is simple.
\end{theorem}

In \cite[\S4]{SGT20} the field $B$ is a diagonal matrix field with a single nonzero entry, given by a smooth nonnegative bump function, and the proof is written for an upper edge. There the perturbation $A-tB$ lowers the quadratic form; at a quasimomentum where the edge is attained by two bands, one of the crossing eigenvalues is shown to decrease at least at a rate $\frac{7}{12}\theta t$, while the other one decreases at most at the rate $\frac{5}{12}\theta t$, for some $\theta>0$; hence the new minimum is attained by a single band. At a lower edge the roles of the two directions are interchanged: one must push one of the crossing eigenvalues \emph{up} faster than the other, so the same estimates are applied to $A+tB$, that is, to the field $-B$ in the statement of \cref{thm:SGT}. This is why that statement allows $B\in\F$ of either sign. The authors state that the proof for a lower endpoint is identical; the coefficients there are assumed to be real, symmetric, uniformly coercive and in $W^{1,\infty}$, exactly as in the definition of $\E$. The words ``corresponding gap'' refer to the gap of $L_{A-tB}$ that contains any fixed interval $[r,s]$ inside $(a,b)$; it exists for small $t$ by \cref{lem:VI}. Note also that $tB\to0$ in $\F$ as $t\to0$.

\begin{proposition}\label{prop:DINI}
The sets $\mathcal D_I$ and $\mathcal N_I$ are open in $\E$ and $\F$-dense in $\mathcal V_I$.
\end{proposition}

\begin{proof}
Openness follows from \eqref{eq:DINI}, because $\mathcal V_I^m$ is open by \cref{lem:VI}, $\mathcal S_m^{\max}$ and $\mathcal S_{m+1}^{\min}$ are open by \cref{lem:Sopen}, and $\mathcal P_m^{\max}$ and $\mathcal P_{m+1}^{\min}$ are open by \cref{thm:singleorbit}.

For density, let $A\in\mathcal V_I$, put $m=m_I(A)$, and let $\mathcal W$ be a neighbourhood of $0$ in $\F$. Since the map $B\mapsto A+B$ is continuous from $\F$ to $\X$ and $\mathcal V_I^m$ is open, we may choose neighbourhoods $\mathcal W_1,\dots,\mathcal W_4$ of $0$ in $\F$ such that $\mathcal W_1+\dots+\mathcal W_4\subset\mathcal W$ and $A+B\in\mathcal V_I^m$ for every $B\in\mathcal W_1+\dots+\mathcal W_4$. We perform four successive perturbations, each chosen so small that the properties already achieved are preserved; this is possible because each property is open.

First, if the lower edge is not simple, \cref{thm:SGT} gives $B_1\in\mathcal W_1$ such that $A_1=A+B_1$ has a simple lower edge, that is, $A_1\in\mathcal S_m^{\max}$ by \cref{lem:simpleedge}; otherwise put $B_1=0$. Second, choose a neighbourhood $\mathcal W_2'\subset\mathcal W_2$ with $A_1+\mathcal W_2'\subset\mathcal S_m^{\max}$, which exists by \cref{lem:Sopen}; applying \cref{thm:SGT} to the upper edge if necessary, we find $B_2\in\mathcal W_2'$ such that $A_2=A_1+B_2\in\mathcal S_m^{\max}\cap\mathcal S_{m+1}^{\min}\cap\mathcal V_I^m=\mathcal D_I\cap\mathcal V_I^m$. This proves the $\F$-density of $\mathcal D_I$. Third, choose $\mathcal W_3'\subset\mathcal W_3$ with $A_2+\mathcal W_3'\subset\mathcal S_{m+1}^{\min}\cap\mathcal S_m^{\max}$; by \cref{thm:singleorbit} there is $B_3\in\mathcal W_3'$ with $A_3=A_2+B_3\in\mathcal P_m^{\max}$. Fourth, choose $\mathcal W_4'\subset\mathcal W_4$ with $A_3+\mathcal W_4'\subset\mathcal P_m^{\max}\cap\mathcal S_{m+1}^{\min}$, which is possible because both sets are open; by \cref{thm:singleorbit} there is $B_4\in\mathcal W_4'$ with $A_4=A_3+B_4\in\mathcal P_{m+1}^{\min}$. Then $A_4=A+B_1+\dots+B_4$ with $B_1+\dots+B_4\in\mathcal W$, and $A_4\in\mathcal V_I^m\cap\mathcal P_m^{\max}\cap\mathcal P_{m+1}^{\min}=\mathcal N_I\cap\mathcal V_I^m$ by \eqref{eq:DINI}.
\end{proof}

\subsection{Proof of Theorem A}

\begin{lemma}\label{lem:Ginclusion}
Let $A\in\E$ be such that $A\in\mathcal N_I$ for every rational interval $I=[r,s]$, $0<r<s$, with $A\in\mathcal V_I$. Then $A\in\mathcal G$.
\end{lemma}

\begin{proof}
Let $(a,b)$ be a spectral gap of $L_A$, and choose rational numbers $r,s$ with $a<r<s<b$; then $0<r$ because $a\ge0$. Hence $A\in\mathcal V_I$ for $I=[r,s]$, and therefore $A\in\mathcal N_I$. By \cref{lem:VI}, $(a,b)$ is the gap containing $I$, so both of its edges are simple and nondegenerate, and each is attained on a single time-reversal orbit. By \cref{lem:simpleedge}, $a$ is attained only by $\lambda_m$, and $\lambda_m(A,k)$ is simple at each attaining $k$; likewise for $b$ and $\lambda_{m+1}$. This proves \ref{it:main1} and \ref{it:main3}. Moreover the set of quasimomenta attaining $a$ is $M_m^{\max}(A)$, which is a single orbit $\{k_0,-k_0\}$ because $A\in\mathcal P_m^{\max}$ by \eqref{eq:DINI}; it is one point if $k_0\in\TTR$ and two points otherwise. The same holds for $b$. This proves \ref{it:main2}.
\end{proof}

\begin{proof}[Proof of Theorem~A]
Apply \cref{lem:baire} to the countable family of rational intervals $I$, with $\mathcal S_I=\mathcal V_I$ and $\mathcal N_I$ as above; the hypotheses hold by \cref{lem:VI,prop:DINI}. The resulting set $\mathcal R$ consists of those $A$ with $A\in\mathcal N_I$ whenever $A\in\mathcal V_I$, so $\mathcal R\subset\mathcal G$ by \cref{lem:Ginclusion}. Both assertions of Theorem~A therefore follow from \cref{lem:baire}.
\end{proof}

\section{Complementary remarks}\label{sec:remarks}

\subsection{The bottom of the spectrum}

For $\eta\in\R^d$ let $\chi_\eta\in\Hper$ be the periodic corrector, the unique real solution with $\int_\Y\chi_\eta\dd x=0$ of
\begin{equation}\label{eq:corrector}
-\operatorname{div}\big(A(\eta+\nabla\chi_\eta)\big)=0\quad\text{in }\Y,
\end{equation}
which exists by the Lax--Milgram lemma, and let $A^{\hom}$ be the homogenized matrix,
\begin{equation}\label{eq:Ahom}
\xi\cdot A^{\hom}\eta=\frac1{\abs\Y}\int_\Y A(\eta+\nabla\chi_\eta)\cdot(\xi+\nabla\chi_\xi)\dd x
\end{equation}
\cite[Chapter~1]{BLP78}, \cite[Chapter~1]{JKO94}. The following identity is classical \cite{CV97,BS04}; we include a short proof based on the lemmas above, since it is used in the proof of \cref{thm:Morse}.

\begin{proposition}\label{prop:bottom}
For every $A\in\E$, $\lambda_1(A,0)=0$ is simple, $\nabla_k\lambda_1(A,0)=0$, and $D_k^2\lambda_1(A,0)=2A^{\hom}$. Moreover $A^{\hom}\ge\alpha_AI$.
\end{proposition}

\begin{proof}
Simplicity is \cref{lem:fiber}\ref{it:fiber-e}, and since $0\in\TTR$ the gradient vanishes by \cref{lem:realgauge}\ref{it:rg-a}. Let $\psi(\kappa)$ be the real gauge of \cref{lem:realgauge} with $k_0=0$. Then $u_*=\psi(0)$ is a real normalized element of the kernel of $L_A(0)$, hence the constant $u_*=\pm\abs\Y^{-1/2}$. Fix $\xi\in\R^d$. All Floquet multipliers at $k_0=0$ equal $1$, so \eqref{eq:floquetTR} shows that $w=h_\xi-u_*\,\xi\cdot x$ is $\Gamma$-periodic; it lies in $C^1(\Y)$ by \cref{lem:diffeq}. Since $\nabla h_\xi=u_*\xi+\nabla w$ and $-\operatorname{div}(A\nabla h_\xi)=0$ by \eqref{eq:diffeq}, the periodic function $w/u_*$ solves \eqref{eq:corrector} with $\eta=\xi$, and so $\nabla h_\xi=u_*(\xi+\nabla\chi_\xi)$ by uniqueness of the corrector up to constants.

Next we differentiate the group-velocity formula \eqref{eq:groupvelocity}. The current $\omega(\kappa)=\Im(\overline{\psi(\kappa)}\nabla\psi(\kappa))$ is a real-analytic $L^1(\Y)$-valued function of $\kappa$, and at $\kappa=0$
\[
\partial_\xi\omega(0)=\Im\big(\overline{ih_\xi}\,\nabla u_*+u_*\,i\nabla h_\xi\big)=u_*\nabla h_\xi=u_*^2(\xi+\nabla\chi_\xi),
\]
because $u_*$ is a real constant. Hence, for $\eta,\xi\in\R^d$,
\[
\eta\cdot D_k^2\lambda_1(A,0)\,\xi=\partial_\xi\partial_\eta\lambda_1(A,0)=2\,\eta\cdot\int_\Y A\,\partial_\xi\omega(0)\dd x=\frac2{\abs\Y}\int_\Y A(\xi+\nabla\chi_\xi)\cdot\eta\dd x .
\]
Testing \eqref{eq:corrector} for $\chi_\xi$ with $\chi_\eta$ gives $\int_\Y A(\xi+\nabla\chi_\xi)\cdot\nabla\chi_\eta\dd x=0$; therefore the right-hand side equals $2\,\eta\cdot A^{\hom}\xi$ by \eqref{eq:Ahom}. Finally, $\int_\Y\nabla\chi_\eta=0$, so $\int_\Y\abs{\eta+\nabla\chi_\eta}^2=\abs\Y\abs\eta^2+\int_\Y\abs{\nabla\chi_\eta}^2$, and ellipticity gives $\eta\cdot A^{\hom}\eta\ge\alpha_A\abs\eta^2$.
\end{proof}

\subsection{Dimension one}

\begin{remark}\label{rem:1d}
Theorems~A and~B are stated for $d\ge2$, and the argument of \cref{sec:nonTR} is genuinely multidimensional, since \cref{lem:ranktwo} produces two independent gradients. In dimension one no genericity is needed. Indeed, let $\Gamma=\ell\Z$ and let $a$ be a positive $\ell$-periodic Lipschitz function. The discriminant $\Delta(\lambda)$ of $-(au')'=\lambda u$, the trace of the monodromy matrix over one period, is an entire function, and the band functions are determined by $\Delta(\lambda_n(k))=2\cos(k\ell)$. At an endpoint $\lambda_0$ of an open gap one has $\Delta(\lambda_0)=\pm2$ and $\Delta'(\lambda_0)\ne0$, and the corresponding periodic or antiperiodic eigenvalue is simple \cite[Chapter~2]{Eas73}, \cite[Chapter~1]{BES13}. Differentiating $\Delta(\lambda_n(k))=2\cos(k\ell)$ twice at the quasimomentum $k_0\in\{0,\pi/\ell\}$ attaining $\lambda_0$, where $\lambda_n'(k_0)=0$, gives
\[
\lambda_n''(k_0)=-\frac{2\ell^2\cos(k_0\ell)}{\Delta'(\lambda_0)}\ne0 .
\]
\end{remark}

\subsection{Scope}

\begin{remark}\label{rem:scalar}
The perturbations used in this paper are arbitrary symmetric matrix fields, and this is used in an essential way in \cref{lem:tensorrigidity}, \cref{prop:cone} and \cref{thm:singleorbit} (see \cref{rem:fullmatrix}). Theorem~B concerns critical points at which the band eigenvalue is simple. Near quasimomenta where two bands cross, the band functions are in general not differentiable, and Theorem~B says nothing about them; this is why Theorem~A is formulated for spectral edges, where simplicity is available generically by \cref{thm:SGT}.
\end{remark}

\appendix
\section{Uniform estimates and a blow-up lemma}\label{app:blowup}

\begin{lemma}[Uniform interior estimate]\label{lem:uniform}
Let $0<\alpha\le\beta$, $L\ge0$, $\Lambda\ge0$ and $p\in(d,\infty)$. There is a constant $C$, depending only on $d,\alpha,\beta,L,\Lambda$ and $p$, with the following property. Let $\tilde A\in W^{1,\infty}(B_4;\Sym)$ satisfy $\alpha I\le\tilde A\le\beta I$ and $\abs{\tilde A(x)-\tilde A(y)}\le L\abs{x-y}$ for $x,y\in B_4$, let $c\in\R$ with $\abs c\le\Lambda$, and let $V\in H^1(B_4)$ be a real weak solution of $\operatorname{div}(\tilde A\nabla V)+cV=0$ in $B_4$. Then
\[
\norm{V}_{W^{2,p}(B_2)}\le C\norm{V}_{L^2(B_4)} .
\]
\end{lemma}

\begin{proof}
First, the local boundedness estimate for weak solutions of divergence-form equations with bounded coefficients \cite[Theorem~8.17]{GT01}, applied to $V$ and to $-V$ on balls of radius $\frac12$ centred at points of $\overline{B_3}$, gives $\sup_{B_3}\abs V\le C\norm{V}_{L^2(B_4)}$, with $C$ depending only on $d,\alpha,\beta$ and $\Lambda$. Next, by \cref{prop:regularity}, $V\in W^{2,q}_{\mathrm{loc}}(B_4)$ for every $q<\infty$, and $V$ is a strong solution of the nondivergence equation $\tilde A:D^2V+(\operatorname{div}\tilde A)\cdot\nabla V+cV=0$. The leading coefficients of this equation have modulus of continuity at most $Lr$, and its lower-order coefficients are bounded by $dL$ and $\Lambda$. Therefore the interior $W^{2,p}$-estimate \cite[Theorem~9.11]{GT01} applies with constants depending only on these quantities and gives
\[
\norm{V}_{W^{2,p}(B_2)}\le C\norm{V}_{L^p(B_3)}\le C\abs{B_3}^{1/p}\sup_{B_3}\abs V\le C'\norm{V}_{L^2(B_4)} .\qedhere
\]
\end{proof}

\begin{lemma}[Doubling scales]\label{lem:doubling}
Let $v\in L^2(B_{\rho_0})$, put $\mathcal I(\rho)=\int_{B_\rho}v^2\dd x$, and suppose that $\mathcal I(\rho)>0$ for $0<\rho<\rho_0$ and that $\limsup_{\rho\downarrow0}\rho^{-\mu}\mathcal I(\rho)=\infty$ for some $\mu>0$. Then for every $K>1$ there are $\rho_j\downarrow0$ with $\mathcal I(K\rho_j)\le K^\mu\,\mathcal I(\rho_j)$ for all $j$.
\end{lemma}

\begin{proof}
It suffices to show that for every $\rho_*\in(0,\rho_0/K)$ there is $\rho\in(0,\rho_*]$ with $\mathcal I(K\rho)\le K^\mu\mathcal I(\rho)$. Suppose, to the contrary, that $\mathcal I(K\rho)>K^\mu\mathcal I(\rho)$ for every $\rho\in(0,\rho_*]$. Iterating, we get $\mathcal I(K^{-i}\rho_*)<K^{-i\mu}\mathcal I(\rho_*)$ for every $i\in\N$. Let $0<\rho\le\rho_*$ and choose $i$ with $K^{-i-1}\rho_*<\rho\le K^{-i}\rho_*$. Since $\mathcal I$ is nondecreasing,
\[
\mathcal I(\rho)\le\mathcal I(K^{-i}\rho_*)<K^{-i\mu}\mathcal I(\rho_*)<\Big(\frac{K\rho}{\rho_*}\Big)^\mu\mathcal I(\rho_*) .
\]
Consequently $\rho^{-\mu}\mathcal I(\rho)$ is bounded on $(0,\rho_*]$, which contradicts the hypothesis.
\end{proof}

\begin{proposition}[Blow-up]\label{prop:blowup}
Let $\tilde A\in W^{1,\infty}(B_{\rho_0};\Sym)$ be uniformly positive definite with $\tilde A(0)=I$, let $\lambda\in\R$, and let $\tilde v\in H^1(B_{\rho_0})$ be a real weak solution of $\operatorname{div}(\tilde A\nabla\tilde v)+\lambda\tilde v=0$ in $B_{\rho_0}$ which does not vanish identically and satisfies $\tilde v(0)=0$ and $\nabla\tilde v(0)=0$. Then there are $\rho_j\downarrow0$, $c_j>0$ and a harmonic function $P$ in $B_2$ with
\[
\int_{B_1}P^2\dd y=1,\qquad P(0)=0,\qquad\nabla P(0)=0,
\]
such that $V_j(y)=\tilde v(\rho_jy)/c_j$ converges to $P$ in $C^1(\overline{B_{3/2}})$.
\end{proposition}

\begin{proof}
By \cref{prop:regularity}, $\tilde v\in C^1(B_{\rho_0})$, so the conditions at $0$ make sense. Let $\mathcal I(\rho)=\int_{B_\rho}\tilde v^2\dd y$. If $\mathcal I(\rho)=0$ for some $\rho>0$, then $\tilde v$ vanishes on $B_\rho$ and hence identically, by \cref{thm:UCP}; therefore $\mathcal I(\rho)>0$ for all $\rho\in(0,\rho_0)$. Moreover, since $\tilde v\not\equiv0$, \cref{thm:UCP}(a) shows that $\tilde v$ does not vanish to infinite order at $0$, so there is $\mu>0$ with $\limsup_{\rho\downarrow0}\rho^{-\mu}\mathcal I(\rho)=\infty$. Hence \cref{lem:doubling} with $K=4$ provides $\rho_j\downarrow0$ with $4\rho_j<\rho_0$ and $\mathcal I(4\rho_j)\le4^\mu\mathcal I(\rho_j)$.

Put $c_j=(\rho_j^{-d}\mathcal I(\rho_j))^{1/2}>0$ and $V_j(y)=\tilde v(\rho_jy)/c_j$ for $y\in B_4$. Changing variables, $\int_{B_1}V_j^2\dd y=1$ and $\int_{B_4}V_j^2\dd y=\rho_j^{-d}\mathcal I(4\rho_j)/c_j^2\le4^\mu$. Moreover $V_j$ is a weak solution of
\[
\operatorname{div}(\tilde A_j\nabla V_j)+\rho_j^2\lambda V_j=0\quad\text{in }B_4,\qquad\tilde A_j(y)=\tilde A(\rho_jy),
\]
where $\tilde A_j$ has the same ellipticity constants as $\tilde A$ and Lipschitz constant at most $\rho_j\ell$, where $\ell$ is the Lipschitz constant of $\tilde A$, and where $\abs{\rho_j^2\lambda}\le\abs\lambda$ for $\rho_j\le1$. Fix $p>d$. By \cref{lem:uniform}, $\norm{V_j}_{W^{2,p}(B_2)}\le C$ with $C$ independent of $j$. Consequently, by the Sobolev embedding $W^{2,p}(B_2)\hookrightarrow C^{1,1-d/p}(\overline{B_2})$ \cite[Theorem~7.26]{GT01}, the functions $V_j$ and their gradients are bounded and equicontinuous on $\overline{B_{3/2}}$. By the Arzel\`a--Ascoli theorem, and since bounded sets in $H^1(B_2)$ are weakly sequentially compact, a subsequence (not relabelled) converges in $C^1(\overline{B_{3/2}})$ and weakly in $H^1(B_2)$ to a function $P\in H^1(B_2)\cap C^1(\overline{B_{3/2}})$.

We now identify the limit. For $\varphi\in C_c^\infty(B_2)$ we have $\int\tilde A_j\nabla V_j\cdot\nabla\varphi\dd y=\rho_j^2\lambda\int V_j\varphi\dd y$. Since $\abs{\tilde A_j(y)-I}\le\rho_j\ell\abs y\to0$ uniformly on $B_2$, the fields $\tilde A_j\nabla\varphi$ converge to $\nabla\varphi$ uniformly, while $\nabla V_j\rightharpoonup\nabla P$ weakly in $L^2(B_2)$; hence the left-hand side tends to $\int\nabla P\cdot\nabla\varphi\dd y$. The right-hand side tends to $0$ because $\int V_j^2$ is bounded. Therefore $P$ is weakly harmonic in $B_2$, and by Weyl's lemma it is a smooth harmonic function. Finally, uniform convergence on $\overline{B_1}$ gives $\int_{B_1}P^2\dd y=\lim_j\int_{B_1}V_j^2\dd y=1$, and $C^1$ convergence at $0$ gives $P(0)=\lim_jV_j(0)=0$ and $\nabla P(0)=\lim_j(\rho_j/c_j)\nabla\tilde v(0)=0$.
\end{proof}

\section{A subspace and the positive cone}\label{app:cone}

\begin{lemma}\label{lem:cone}
Let $\mathcal L\subset\Sym$ be a linear subspace. Then exactly one of the following holds:
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:cone-a} $\mathcal L$ contains a positive definite matrix;
\item\label{it:cone-b} there is $M\in\Sym$ with $M\ge0$, $M\ne0$ and $M:X=0$ for every $X\in\mathcal L$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose that \ref{it:cone-a} fails. Then the subspace $\mathcal L$ and the open convex cone $\mathcal P=\{P\in\Sym:P>0\}$ are disjoint nonempty convex subsets of the Euclidean space $(\Sym,:)$, and each coincides with its relative interior. Hence, by the separation theorem \cite[Theorem~11.3]{Roc70}, there are $M\in\Sym\setminus\{0\}$ and $c\in\R$ with
\[
M:X\le c\le M:P\qquad\text{for all }X\in\mathcal L,\ P\in\mathcal P .
\]
Since $\mathcal L$ is a linear space, replacing $X$ by $\tau X$ with arbitrary $\tau\in\R$ shows that $M:X=0$ for every $X\in\mathcal L$. Consequently $c\ge0$, because $0\in\mathcal L$. Moreover, replacing $P$ by $\eps P$ and letting $\eps\downarrow0$ shows that $c\le0$; thus $c=0$ and $M:P\ge0$ for every $P>0$. For $z\in\R^d$ and $\eps>0$ the matrix $P_\eps=z\otimes z+\eps I$ is positive definite, so $z\cdot Mz+\eps\tr M=M:P_\eps\ge0$; letting $\eps\downarrow0$ gives $z\cdot Mz\ge0$. Therefore $M\ge0$, and \ref{it:cone-b} holds.

Conversely, suppose that both \ref{it:cone-a} and \ref{it:cone-b} hold, with $P\in\mathcal L$ positive definite and $M$ as in \ref{it:cone-b}. Writing $M=\sum_j\mu_jv_j\otimes v_j$ with $\mu_j>0$ and at least one term, we get $0=M:P=\sum_j\mu_j\,v_j\cdot Pv_j>0$, a contradiction. Hence the two alternatives are mutually exclusive.
\end{proof}

\section{Parametric transversality}\label{app:sard}

\begin{lemma}\label{lem:sard}
Let $\mathcal P\subset\R^N$ and $U\subset\R^d$ be open, and let $\Phi\in C^\infty(\mathcal P\times U;\R^d)$. Suppose that the differential $D\Phi(t,k):\R^N\times\R^d\to\R^d$ is onto at every point of $\Phi^{-1}(0)$. Then, for almost every $t\in\mathcal P$, zero is a regular value of $k\mapsto\Phi(t,k)$; that is, $D_k\Phi(t,k)$ is invertible at every $k\in U$ with $\Phi(t,k)=0$.
\end{lemma}

\begin{proof}
By the regular value theorem, $Z=\Phi^{-1}(0)$ is a smooth submanifold of $\mathcal P\times U$ of dimension $N$, and its tangent space at $(t,k)$ is $T_{(t,k)}Z=\{(\tau,\xi):D_t\Phi\,\tau+D_k\Phi\,\xi=0\}$. Let $\pi:Z\to\mathcal P$ be the restriction of the projection $(t,k)\mapsto t$; its differential maps $(\tau,\xi)$ to $\tau$. We claim that, at a point $(t,k)\in Z$, $D\pi$ is onto if and only if $D_k\Phi(t,k)$ is onto. Indeed, suppose first that $D_k\Phi$ is onto. Given $\tau\in\R^N$, choose $\xi$ with $D_k\Phi\,\xi=-D_t\Phi\,\tau$; then $(\tau,\xi)\in T_{(t,k)}Z$, so $D\pi$ is onto. Conversely, suppose that $D\pi$ is onto, and let $y\in\R^d$. Since $D\Phi$ is onto, there is $(\tau,\xi)$ with $D_t\Phi\,\tau+D_k\Phi\,\xi=y$. Since $D\pi$ is onto, there is $\xi_0$ with $(\tau,\xi_0)\in T_{(t,k)}Z$, that is, $D_t\Phi\,\tau+D_k\Phi\,\xi_0=0$. Subtracting gives $D_k\Phi(\xi-\xi_0)=y$, so $D_k\Phi$ is onto. This proves the claim. By Sard's theorem \cite[\S\S2--3]{Mil65}, the set of critical values of the smooth map $\pi$ between $N$-dimensional manifolds has Lebesgue measure zero. If $t$ is not a critical value of $\pi$, then $D\pi$ is onto at every point of $\pi^{-1}(t)$, and hence, by the claim, the square matrix $D_k\Phi(t,k)$ is onto, and therefore invertible, at every zero $k$ of $\Phi(t,\cdot)$. This is the parametric transversality theorem; see also \cite[Chapter~2, \S3]{GP74}.
\end{proof}

\section*{Data availability}
No data were generated or analysed in this work.


\begin{thebibliography}{BLP78}

\bibitem[AKS62]{AKS62}
N.~Aronszajn, A.~Krzywicki, and J.~Szarski, \emph{A unique continuation theorem for exterior differential forms on {R}iemannian manifolds}, Ark. Mat. \textbf{4} (1962), 417--453.

\bibitem[BES13]{BES13}
B.~M. Brown, M.~S.~P. Eastham, and K.~M. Schmidt, \emph{Periodic Differential Operators}, Operator Theory: Advances and Applications, vol.~230, Birkh\"auser/Springer, Basel, 2013. \doi{10.1007/978-3-0348-0528-5}.

\bibitem[Bir04]{Bir04}
M.~Sh. Birman, \emph{On the homogenization procedure for periodic operators in a neighborhood of an edge of an internal gap}, St. Petersburg Math. J. \textbf{15} (2004), no.~4, 507--513.

\bibitem[BK20]{BK20}
G.~Berkolaiko and M.~Kha, \emph{Degenerate band edges in periodic quantum graphs}, Lett. Math. Phys. \textbf{110} (2020), 2965--2982.

\bibitem[BLP78]{BLP78}
A.~Bensoussan, J.-L. Lions, and G.~Papanicolaou, \emph{Asymptotic Analysis for Periodic Structures}, Studies in Mathematics and its Applications, vol.~5, North-Holland, Amsterdam, 1978.

\bibitem[BS04]{BS04}
M.~Sh. Birman and T.~A. Suslina, \emph{Second order periodic differential operators. {T}hreshold properties and homogenization}, St. Petersburg Math. J. \textbf{15} (2004), no.~5, 639--714.

\bibitem[CDK26]{CDK26}
J.~Choi, H.~Dong, and S.~Kim, \emph{Refined regularity at critical points for linear elliptic equations}, J. London Math. Soc. (2026), e70423. \doi{10.1112/jlms.70423}; arXiv:2506.08281.

\bibitem[CdV91]{CdV91}
Y.~Colin de Verdi\`ere, \emph{Sur les singularit\'es de van {H}ove g\'en\'eriques}, M\'em. Soc. Math. France (N.S.) \textbf{46} (1991), 99--109.

\bibitem[CV97]{CV97}
C.~Conca and M.~Vanninathan, \emph{Homogenization of periodic structures via {B}loch decomposition}, SIAM J. Appl. Math. \textbf{57} (1997), no.~6, 1639--1659.

\bibitem[DKS20]{DKS20}
N.~Do, P.~Kuchment, and F.~Sottile, \emph{Generic properties of dispersion relations for discrete periodic operators}, J. Math. Phys. \textbf{61} (2020), 103502.

\bibitem[Eas73]{Eas73}
M.~S.~P. Eastham, \emph{The Spectral Theory of Periodic Differential Equations}, Scottish Academic Press, Edinburgh, 1973.

\bibitem[FH26]{FH26}
X.~Fu and Z.~Huang, \emph{Absence of flat bands for generic periodic tensors}, preprint (2026), arXiv:2612.10563.

\bibitem[Fil01]{Fil01}
N.~Filonov, \emph{Second-order elliptic equation of divergence form having a compactly supported solution}, J. Math. Sci. (N.Y.) \textbf{106} (2001), no.~3, 3078--3086.

\bibitem[FK18]{FK18}
N.~Filonov and I.~Kachkovskiy, \emph{On the structure of band edges of 2-dimensional periodic elliptic operators}, Acta Math. \textbf{221} (2018), 59--80.

\bibitem[GL86]{GL86}
N.~Garofalo and F.-H. Lin, \emph{Monotonicity properties of variational integrals, {$A_p$} weights and unique continuation}, Indiana Univ. Math. J. \textbf{35} (1986), 245--268. \doi{10.1512/iumj.1986.35.35015}.

\bibitem[GL87]{GL87}
N.~Garofalo and F.-H. Lin, \emph{Unique continuation for elliptic operators: a geometric-variational approach}, Comm. Pure Appl. Math. \textbf{40} (1987), 347--366.

\bibitem[GP74]{GP74}
V.~Guillemin and A.~Pollack, \emph{Differential Topology}, Prentice-Hall, Englewood Cliffs, NJ, 1974.

\bibitem[GT01]{GT01}
D.~Gilbarg and N.~S. Trudinger, \emph{Elliptic Partial Differential Equations of Second Order}, Classics in Mathematics, Springer, Berlin, 2001 (reprint of the 1998 edition).

\bibitem[JKO94]{JKO94}
V.~V. Jikov, S.~M. Kozlov, and O.~A. Oleinik, \emph{Homogenization of Differential Operators and Integral Functionals}, Springer, Berlin, 1994.

\bibitem[Kat95]{Kat95}
T.~Kato, \emph{Perturbation Theory for Linear Operators}, Classics in Mathematics, Springer, Berlin, 1995 (reprint of the 1980 edition). \doi{10.1007/978-3-642-66282-9}.

\bibitem[KP07]{KP07}
P.~Kuchment and Y.~Pinchover, \emph{Liouville theorems and spectral edge behavior on abelian coverings of compact manifolds}, Trans. Amer. Math. Soc. \textbf{359} (2007), 5777--5815.

\bibitem[KR00]{KR00}
F.~Klopp and J.~Ralston, \emph{Endpoints of the spectrum of periodic operators are generically simple}, Methods Appl. Anal. \textbf{7} (2000), 459--464.

\bibitem[KR12]{KR12}
P.~Kuchment and A.~Raich, \emph{Green's function asymptotics near the internal edges of spectra of periodic elliptic operators. {S}pectral edge case}, Math. Nachr. \textbf{285} (2012), 1880--1894.

\bibitem[KS87]{KS87}
W.~Kirsch and B.~Simon, \emph{Comparison theorems for the gap of {S}chr\"odinger operators}, J. Funct. Anal. \textbf{75} (1987), 396--410.

\bibitem[Kuc93]{Kuc93}
P.~Kuchment, \emph{Floquet Theory for Partial Differential Equations}, Operator Theory: Advances and Applications, vol.~60, Birkh\"auser, Basel, 1993.

\bibitem[Kuc16]{Kuc16}
P.~Kuchment, \emph{An overview of periodic elliptic operators}, Bull. Amer. Math. Soc. (N.S.) \textbf{53} (2016), 343--414.

\bibitem[Kuc23]{Kuc23}
P.~Kuchment, \emph{Analytic and algebraic properties of dispersion relations ({B}loch varieties) and {F}ermi surfaces: what is known and unknown}, J. Math. Phys. \textbf{64} (2023), 113504.

\bibitem[Lin91]{Lin91}
F.-H. Lin, \emph{Nodal sets of solutions of elliptic and parabolic equations}, Comm. Pure Appl. Math. \textbf{44} (1991), 287--308.

\bibitem[Mil65]{Mil65}
J.~W. Milnor, \emph{Topology from the Differentiable Viewpoint}, University Press of Virginia, Charlottesville, 1965.

\bibitem[Mil74]{Mil74}
K.~Miller, \emph{Nonunique continuation for uniformly parabolic and elliptic equations in self-adjoint divergence form with {H}\"older continuous coefficients}, Arch. Rational Mech. Anal. \textbf{54} (1974), 105--117.

\bibitem[Pli63]{Pli63}
A.~Pli\'s, \emph{On non-uniqueness in {C}auchy problem for an elliptic second order differential equation}, Bull. Acad. Polon. Sci. S\'er. Sci. Math. Astronom. Phys. \textbf{11} (1963), 95--100.

\bibitem[PS17]{PS17}
L.~Parnovski and R.~Shterenberg, \emph{Perturbation theory for spectral gap edges of 2{D} periodic {S}chr\"odinger operators}, J. Funct. Anal. \textbf{273} (2017), 444--470.

\bibitem[Roc70]{Roc70}
R.~T. Rockafellar, \emph{Convex Analysis}, Princeton Mathematical Series, vol.~28, Princeton University Press, Princeton, NJ, 1970.

\bibitem[RS78]{RS78}
M.~Reed and B.~Simon, \emph{Methods of Modern Mathematical Physics. {IV}. {A}nalysis of Operators}, Academic Press, New York, 1978.

\bibitem[SGT20]{SGT20}
S.~Sivaji Ganesh and V.~Tewary, \emph{Generic simplicity of spectral edges and applications to homogenization}, Asymptot. Anal. \textbf{116} (2020), 219--248. \doi{10.3233/ASY-191542}; arXiv:1807.00917.

\bibitem[TY26]{TY26}
Z.~Tao and M.~Yang, \emph{Band edges of periodic {S}chr\"odinger operators are generically isolated and nondegenerate}, preprint (2026), arXiv:2608.30189.

\bibitem[Ves02]{Ves02}
I.~Veseli\'c, \emph{Localization for random perturbations of periodic {S}chr\"odinger operators with regular {F}loquet eigenvalues}, Ann. Henri Poincar\'e \textbf{3} (2002), 389--409.

\end{thebibliography}
\end{document}